\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor={blue!45!black},citecolor={blue!45!black},urlcolor={blue!45!black},pdfdisplaydoctitle]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book II, Tome A: The Climb to the Motives},
  pdfauthor={Claude Opus 5.5 (Anthropic), effort max}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\BT}{BT}
\newcommand{\dd}{\mathrm d}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\IIAid}{2612.02921v2}
\newcommand{\IIA}{\hyperlink{bookIIA}{II.A}}

\makeatletter
\newcommand{\tn}[1]{\@ifundefined{tn@#1}{\PackageError{iiarefs}{Book II.A label #1 is not defined}{}}{\csname tn@#1\endcsname}}
\newcommand{\tp}[1]{\@ifundefined{tp@#1}{\PackageError{iiarefs}{Book II.A label #1 is not defined}{}}{\csname tp@#1\endcsname}}
\makeatother
\makeatletter
\@namedef{tn@ch05-genus2-mixed-explicit}{5.90}\@namedef{tp@ch05-genus2-mixed-explicit}{355}
\@namedef{tn@ch05-genus2-mixed-theta-obstruction}{5.89}\@namedef{tp@ch05-genus2-mixed-theta-obstruction}{353}
\@namedef{tn@ch05-lt-comparison}{5.117}\@namedef{tp@ch05-lt-comparison}{380}
\@namedef{tn@ch05-lt-pd}{5.115}\@namedef{tp@ch05-lt-pd}{378}
\@namedef{tn@ch05-lt-smith}{5.118}\@namedef{tp@ch05-lt-smith}{383}
\@namedef{tn@ch:nonordinary-theta}{10}\@namedef{tp@ch:nonordinary-theta}{892}
\@namedef{tn@cor-ch06-test-case}{6.159}\@namedef{tp@cor-ch06-test-case}{545}
\@namedef{tn@cor-p2-index-without-cyclotomic-base}{6.5}\@namedef{tp@cor-p2-index-without-cyclotomic-base}{395}
\@namedef{tn@cor-p4-polynomial}{7.34}\@namedef{tp@cor-p4-polynomial}{584}
\@namedef{tn@cor:ch04-elliptic-nonhopf-closure}{4.129}\@namedef{tp@cor:ch04-elliptic-nonhopf-closure}{224}
\@namedef{tn@cor:ch05-colie-curves}{5.26}\@namedef{tp@cor:ch05-colie-curves}{317}
\@namedef{tn@def:ch03-ct-p-basis}{3.7}\@namedef{tp@def:ch03-ct-p-basis}{84}
\@namedef{tn@def:ch05-hodge-pairs}{5.34}\@namedef{tp@def:ch05-hodge-pairs}{322}
\@namedef{tn@ex:ch03-ct-nonreduced}{3.11}\@namedef{tp@ex:ch03-ct-nonreduced}{87}
\@namedef{tn@ex:ordinary-ghost-coherent-boundary}{2.45}\@namedef{tp@ex:ordinary-ghost-coherent-boundary}{60}
\@namedef{tn@ex:ordinary-ghost-nonnoetherian}{2.44}\@namedef{tp@ex:ordinary-ghost-nonnoetherian}{60}
\@namedef{tn@lem-ch15-topos}{15.3}\@namedef{tp@lem-ch15-topos}{1200}
\@namedef{tn@lem-p2-character-independence}{6.2}\@namedef{tp@lem-p2-character-independence}{394}
\@namedef{tn@lem-p4-stable-algebra}{7.33}\@namedef{tp@lem-p4-stable-algebra}{581}
\@namedef{tn@lem:ch04-character-lift-obstruction}{4.190}\@namedef{tp@lem:ch04-character-lift-obstruction}{268}
\@namedef{tn@lem:ch04-multiplicative-colie}{4.189}\@namedef{tp@lem:ch04-multiplicative-colie}{267}
\@namedef{tn@lem:ch04-square-zero-kummer-family}{4.152}\@namedef{tp@lem:ch04-square-zero-kummer-family}{243}
\@namedef{tn@lem:ch05-colie-norm-complete-intersections}{5.24}\@namedef{tp@lem:ch05-colie-norm-complete-intersections}{315}
\@namedef{tn@lem:ch05-colie-surface-edge}{5.23}\@namedef{tp@lem:ch05-colie-surface-edge}{315}
\@namedef{tn@lem:ch05-complete-effectivity}{5.35}\@namedef{tp@lem:ch05-complete-effectivity}{322}
\@namedef{tn@lem:ch05-rational-pair-hom}{5.36}\@namedef{tp@lem:ch05-rational-pair-hom}{322}
\@namedef{tn@prop-appA-tensor}{A.2}\@namedef{tp@prop-appA-tensor}{1262}
\@namedef{tn@prop-ch11-integral-schwarzian}{11.3}\@namedef{tp@prop-ch11-integral-schwarzian}{1088}
\@namedef{tn@prop-ch11-question-e}{11.12}\@namedef{tp@prop-ch11-question-e}{1095}
\@namedef{tn@prop-ch11-regular-count}{11.6}\@namedef{tp@prop-ch11-regular-count}{1090}
\@namedef{tn@prop-ch11-rigidity-fails}{11.4}\@namedef{tp@prop-ch11-rigidity-fails}{1088}
\@namedef{tn@prop-ch11-rigidity-p5}{11.5}\@namedef{tp@prop-ch11-rigidity-p5}{1089}
\@namedef{tn@prop-ch14-BO2}{14.2}\@namedef{tp@prop-ch14-BO2}{1190}
\@namedef{tn@prop-ch14-tensor-expansion}{14.8}\@namedef{tp@prop-ch14-tensor-expansion}{1194}
\@namedef{tn@prop-ch15-products}{15.8}\@namedef{tp@prop-ch15-products}{1203}
\@namedef{tn@prop-ch15-sullivan}{15.10}\@namedef{tp@prop-ch15-sullivan}{1204}
\@namedef{tn@prop-ch16-powers}{16.7}\@namedef{tp@prop-ch16-powers}{1212}
\@namedef{tn@prop-ch16-stokes}{16.10}\@namedef{tp@prop-ch16-stokes}{1215}
\@namedef{tn@prop-ch17-zp}{17.11}\@namedef{tp@prop-ch17-zp}{1227}
\@namedef{tn@prop-p2-first-level-every-nondivisible-base}{6.6}\@namedef{tp@prop-p2-first-level-every-nondivisible-base}{395}
\@namedef{tn@prop-p4-prescribed}{7.36}\@namedef{tp@prop-p4-prescribed}{586}
\@namedef{tn@prop:c-trace-pfaffian}{12.6}\@namedef{tp@prop:c-trace-pfaffian}{1104}
\@namedef{tn@prop:c-trace-quotient-pairing}{12.5}\@namedef{tp@prop:c-trace-quotient-pairing}{1103}
\@namedef{tn@prop:ch03-stable-torsion-defect-correction}{3.102}\@namedef{tp@prop:ch03-stable-torsion-defect-correction}{140}
\@namedef{tn@prop:ch04-colie-torsor-realization}{4.191}\@namedef{tp@prop:ch04-colie-torsor-realization}{269}
\@namedef{tn@prop:ch04-countable-pd-torsion}{4.210}\@namedef{tp@prop:ch04-countable-pd-torsion}{283}
\@namedef{tn@prop:ch04-cyclic-jordan-colie-obstruction}{4.192}\@namedef{tp@prop:ch04-cyclic-jordan-colie-obstruction}{270}
\@namedef{tn@prop:ch04-ec-bbm-height-one}{4.182}\@namedef{tp@prop:ch04-ec-bbm-height-one}{264}
\@namedef{tn@prop:ch04-ec-beta-criterion}{4.184}\@namedef{tp@prop:ch04-ec-beta-criterion}{265}
\@namedef{tn@prop:ch04-reduced-all-test-scalar}{4.202}\@namedef{tp@prop:ch04-reduced-all-test-scalar}{276}
\@namedef{tn@prop:ch05-dyadic-obstruction}{5.38}\@namedef{tp@prop:ch05-dyadic-obstruction}{325}
\@namedef{tn@prop:ch05-general-linear-sections}{5.27}\@namedef{tp@prop:ch05-general-linear-sections}{317}
\@namedef{tn@prop:ch05-ue-entire-group-dependence}{5.44}\@namedef{tp@prop:ch05-ue-entire-group-dependence}{328}
\@namedef{tn@prop:ch05-ue-nonintegrable-lie-line}{5.45}\@namedef{tp@prop:ch05-ue-nonintegrable-lie-line}{329}
\@namedef{tn@subsec:ch03-ct-infinite-boundary}{3.4.3}\@namedef{tp@subsec:ch03-ct-infinite-boundary}{94}
\@namedef{tn@thm-ch11-rank-one}{11.8}\@namedef{tp@thm-ch11-rank-one}{1093}
\@namedef{tn@thm-ch15-shadows}{15.4}\@namedef{tp@thm-ch15-shadows}{1200}
\@namedef{tn@thm-ch16-integration}{16.12}\@namedef{tp@thm-ch16-integration}{1216}
\@namedef{tn@thm-ch17-cochains}{17.19}\@namedef{tp@thm-ch17-cochains}{1232}
\@namedef{tn@thm-ch17-derived}{17.14}\@namedef{tp@thm-ch17-derived}{1230}
\@namedef{tn@thm-ch18-convolution}{18.16}\@namedef{tp@thm-ch18-convolution}{1250}
\@namedef{tn@thm-ch18-endo}{18.10}\@namedef{tp@thm-ch18-endo}{1245}
\@namedef{tn@thm-ch18-omega}{18.12}\@namedef{tp@thm-ch18-omega}{1246}
\@namedef{tn@thm-p1-ample-residues}{8.9}\@namedef{tp@thm-p1-ample-residues}{608}
\@namedef{tn@thm-p1-distribution}{8.7}\@namedef{tp@thm-p1-distribution}{606}
\@namedef{tn@thm-p1-higher-images}{8.6}\@namedef{tp@thm-p1-higher-images}{604}
\@namedef{tn@thm-p1-images}{8.3}\@namedef{tp@thm-p1-images}{604}
\@namedef{tn@thm-p1-joint}{8.2}\@namedef{tp@thm-p1-joint}{603}
\@namedef{tn@thm-p1-plane-images}{8.5}\@namedef{tp@thm-p1-plane-images}{604}
\@namedef{tn@thm-p1-rational-torsion}{8.8}\@namedef{tp@thm-p1-rational-torsion}{607}
\@namedef{tn@thm-p1-threshold}{8.1}\@namedef{tp@thm-p1-threshold}{603}
\@namedef{tn@thm-p2-all-height-finite-index}{6.114}\@namedef{tp@thm-p2-all-height-finite-index}{503}
\@namedef{tn@thm-p2-all-wild-index-shift}{6.4}\@namedef{tp@thm-p2-all-wild-index-shift}{394}
\@namedef{tn@thm-p2-ell-ordinary-unramified-p}{6.13}\@namedef{tp@thm-p2-ell-ordinary-unramified-p}{397}
\@namedef{tn@thm-p2-ell-tame-level-one}{6.9}\@namedef{tp@thm-p2-ell-tame-level-one}{396}
\@namedef{tn@thm-p2-mixed-exact}{6.7}\@namedef{tp@thm-p2-mixed-exact}{395}
\@namedef{tn@thm-p3a-theta-geometric-conclusions}{9.1}\@namedef{tp@thm-p3a-theta-geometric-conclusions}{667}
\@namedef{tn@thm-p3b-synthesis}{9.107}\@namedef{tp@thm-p3b-synthesis}{770}
\@namedef{tn@thm-p4-stable}{7.32}\@namedef{tp@thm-p4-stable}{580}
\@namedef{tn@thm-small-synthesis}{6.113}\@namedef{tp@thm-small-synthesis}{502}
\@namedef{tn@thm-wf-affine}{13.2}\@namedef{tp@thm-wf-affine}{1113}
\@namedef{tn@thm-wf-arbitrary-dense-open}{13.15}\@namedef{tp@thm-wf-arbitrary-dense-open}{1116}
\@namedef{tn@thm-wf-nolift}{13.4}\@namedef{tp@thm-wf-nolift}{1114}
\@namedef{tn@thm-wf-proper-integral-comparison}{13.11}\@namedef{tp@thm-wf-proper-integral-comparison}{1116}
\@namedef{tn@thm-wl-B}{7.3}\@namedef{tp@thm-wl-B}{549}
\@namedef{tn@thm-wl-C}{7.4}\@namedef{tp@thm-wl-C}{549}
\@namedef{tn@thm-wl-regularity}{7.29}\@namedef{tp@thm-wl-regularity}{576}
\@namedef{tn@thm:ch03-ct-image-descent}{3.17}\@namedef{tp@thm:ch03-ct-image-descent}{93}
\@namedef{tn@thm:ch03-ct-inverse-cartier}{3.9}\@namedef{tp@thm:ch03-ct-inverse-cartier}{86}
\@namedef{tn@thm:ch03-ct-matrix-algebra}{3.16}\@namedef{tp@thm:ch03-ct-matrix-algebra}{92}
\@namedef{tn@thm:ch03-ct-smooth-descent}{3.18}\@namedef{tp@thm:ch03-ct-smooth-descent}{93}
\@namedef{tn@thm:ch04-colie-p2-global}{4.196}\@namedef{tp@thm:ch04-colie-p2-global}{272}
\@namedef{tn@thm:ch04-ec-saturated-height-one}{4.178}\@namedef{tp@thm:ch04-ec-saturated-height-one}{261}
\@namedef{tn@thm:ch04-global-beta-counterexample}{4.193}\@namedef{tp@thm:ch04-global-beta-counterexample}{271}
\@namedef{tn@thm:ch04-reduced-dieudonne}{4.201}\@namedef{tp@thm:ch04-reduced-dieudonne}{275}
\@namedef{tn@thm:ch04-square-zero-hom}{4.150}\@namedef{tp@thm:ch04-square-zero-hom}{242}
\@namedef{tn@thm:ch05-colie-minimum-rank}{5.28}\@namedef{tp@thm:ch05-colie-minimum-rank}{319}
\@namedef{tn@thm:ch05-colie-surface}{5.25}\@namedef{tp@thm:ch05-colie-surface}{316}
\@namedef{tn@thm:ch05-complete-reconstruction}{5.37}\@namedef{tp@thm:ch05-complete-reconstruction}{323}
\@namedef{tn@thm:ch05-cyclic-divisibility}{5.101}\@namedef{tp@thm:ch05-cyclic-divisibility}{363}
\@namedef{tn@thm:ch05-delta-all-bases}{5.1}\@namedef{tp@thm:ch05-delta-all-bases}{301}
\@namedef{tn@thm:finite-field-formal-nonembedding}{5.87}\@namedef{tp@thm:finite-field-formal-nonembedding}{352}
\@namedef{tn@thm:ordinary-coefficient-comparison}{2.26}\@namedef{tp@thm:ordinary-coefficient-comparison}{47}
\@namedef{tn@thm:ordinary-frobenius-division}{2.36}\@namedef{tp@thm:ordinary-frobenius-division}{57}
\@namedef{tn@thm:pd-canonical-weight}{1.34}\@namedef{tp@thm:pd-canonical-weight}{17}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\large Companion to\par}
\vspace{4pt}
{\LARGE\bfseries The algebraic geometry of Alexander Grothendieck\\ and its development. Book~II, Tome~A:\\ The Climb to the Motives\par}
\vspace{6pt}
{\large De Rham cohomology, crystals, Barsotti--Tate groups, connections and the divided-power de Rham complex\par}
\vspace{8pt}
{\normalsize AI-created by Claude Opus~5.5 (Anthropic), effort max, from Book~II, Tome~A,\\
AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Opus~5.5 (Anthropic),\\
effort max and high, and Claude Fable~5.2 (Anthropic), effort max.\par}
\vspace{4pt}
{\normalsize Generated under the coordination of Floris Alderliefste.\par}
\vspace{2pt}
{\normalsize No human has checked the mathematics.\par}
\vspace{4pt}
{\small Version~3, 21 December 2026\par}
\end{center}

\begin{abstract}
\noindent Book~II, Tome~A of the series on Grothendieck's mathematics (\hex{\IIAid}, 1332 pages; also at
\url{https://openmaths.org/research/grothendieck/ii-a/}) treats, after Grothendieck's manuscripts, divided powers,
infinitesimal and crystalline sites, Cartier descent, finite group schemes and Dieudonn\'e theory, universal extensions,
Barsotti--Tate groups over local fields, Lefschetz theorems and monodromy in characteristic~\(p\), Gauss--Manin and
projective connections, the weak-formal site, and his divided-power de Rham complex of a simplicial set. This companion
gives its principal new results with their proofs or the steps of their proofs, summarizes six results first posted as
papers of ours, and places others at their pages. Let \(M\) be an \'etale local system of \(\FF_p\)-vector spaces on a
scheme of characteristic~\(p\). The co-Lie complex of the Cartier dual of \(M\) splits on every curve but not on every
smooth projective surface, and the least rank of \(M\) for which it can fail to split is \(4\), \(3\) or \(2\) according
as \(p=2\), \(p=3\) or \(p\geq5\). Over a separated \(p\)-adically complete ring \(A\), a \(p\)-divisible group is
determined by its reduction modulo~\(p\) and its Hodge filtration if and only if \(p\) is odd or \(2A=0\). For
Barsotti--Tate groups of height two over a \(p\)-adic field with \(p\geq5\) and absolute ramification index
\(e=(p-1)p^vk\), \(p\nmid k\), the \(p^{\nu+1}\)-torsion determines Grothendieck's special character of inertia, for
all such groups and fields, exactly when \(\nu\geq v+\lceil(1+\log_p((p-1)k))/2\rceil\); elliptic curves with full
rational \(p\)-torsion and additive potentially good reduction of defect \(m\), which exist over a field of index \(e\)
exactly when \(m\mid p+1\), \(p-1\mid e\) and \(e\geq(p^2-1)/m\), refute his elliptic test case. For every smooth ample divisor, restriction on the Frobenius-bijective part of integral crystalline
cohomology satisfies weak Lefschetz, with an exact formula for the critical rank. For hypersurfaces of degree~\(d\) in
\(\mathbf P^n\), the mod~\(p\) monodromy on the Frobenius-fixed part of \(H^{n-1}(\OO)\) is the full general linear
group, except for one parity of \(d\) in characteristic two, and every number of points modulo~\(p\) occurs in every
open set of parameters exactly when \(d\geq n+2\). Grothendieck's integral Schwarzian is a projectively invariant
cocycle over every base and is rigid for \(p\geq5\). Integration of divided-power forms over simplices is the
divided-power Dirichlet integral; it realizes the shadows of integral cohomology, and the shadow functors are fully
faithful on derived categories.
\end{abstract}

\section*{About Book II, Tome A and this companion}
\addcontentsline{toc}{section}{About Book II, Tome A and this companion}

The series \emph{The algebraic geometry of Alexander Grothendieck and its development} is a reference work on
Grothendieck's mathematics and on his manuscripts in the Montpellier archive, which it cites by cote and scan: each tome
states what a manuscript or a published source claims, proves what holds, corrects what does not, and carries the
mathematics to the present literature. Book~II, Tome~A, \emph{The Climb to the Motives} \cite{IIA}, was written by GPT-6 Astra (OpenAI), ChatGPT Pro
mode, which wrote Chapters~1--5 and~12 and the papers from which Chapters~6--10 and~13 are built, and by Claude Opus~5.5
(Anthropic), which converted those papers into chapters and wrote Chapters~11 and~14--19 and the appendices; Claude
Opus~5.5 and Claude Fable~5.2 (Anthropic) edited it for publication. Its section \emph{New findings} (p.~v) lists its new results with the pages of
their proofs. ``\IIA, Theorem~\tn{thm:ch05-colie-surface} (p.~\tp{thm:ch05-colie-surface})'' is
statement~\tn{thm:ch05-colie-surface} of the tome at \hex{\IIAid}, on its printed page~\tp{thm:ch05-colie-surface}.
Sections~\ref{sec:colie} and~\ref{sec:hodge} give the two results of its first five chapters that bear most on the
field, Sections~\ref{sec:cartier} and~\ref{sec:genus2} two shorter ones, and Sections~\ref{sec:torsion}--\ref{sec:shadows}
the principal results of Chapters~6--8, 11 and~15--17. Six of its results were first posted as papers of ours; Section~\ref{sec:papers}
summarizes them, and Section~\ref{sec:placed} places some of the other new results at their pages. Human work is cited at the page.

\paragraph{How this was checked.} This companion was written by Claude Opus~5.5 (Anthropic) at effort max. Every proof
given here was checked against the tome step by step. The matrix computations of Section~\ref{sec:colie} (the
representations that do not lift and the sections over \(\Z/4\) and \(\Z/9\)) were recomputed exactly by the program in
Appendix~\ref{sec:code}, and the matrix units of Section~\ref{sec:cartier} and the computations of Section~\ref{sec:genus2} by hand. A
search of arXiv, Hexagon, Zenodo, DataCite, OpenAlex, Crossref, aiXiv and ai.viXra found no earlier statement of
Theorems~\ref{thm:surface} and~\ref{thm:bbm}, of part~(b) of Theorem~\ref{thm:rank}, or of the results of
Section~\ref{sec:hodge}. A prior-art reading by Gemini~4 Neon (Google) at extra high effort found the earlier work now
credited for part~(a) of Theorem~\ref{thm:rank} and for Lemma~\ref{lem:lift}, in the proof of Theorem~\ref{thm:hodge},
and in Sections~\ref{sec:cartier} and~\ref{sec:placed}; each of these sources was opened at the place cited.
Section~\ref{sec:cartier} gives the tome's form of classical results, and the fact behind Section~\ref{sec:genus2} is
classical; each of the two sections says what the tome adds. Sections~\ref{sec:torsion}--\ref{sec:shadows} and the last
three paragraphs of Section~\ref{sec:papers} were written on 21 December 2026 by Claude Opus~5.5 at effort max,
which converted Chapters~6--8 of the tome from the papers of GPT-6 Astra and checked their proofs line by
line, and wrote Chapters~11 and~15--17. Where a proof in the tome is long, these sections give its steps with their
places in the tome; the short proofs are given in full. The finite computations printed in the tome are recomputed by
programs deposited with it as ancillary files.
\section{Co-Lie complexes that do not split}\label{sec:colie}

Let \(p\) be a prime and \(S\) a scheme of characteristic~\(p\). For a finite locally free commutative group scheme
\(G\) over \(S\), the co-Lie complex \(\ell_G\) of Illusie \cite[\S\S4.1--4.3, pp.~173--174]{Illusie1972} is a perfect
complex in degrees \([-1,0]\), with \(H^0(\ell_G)=\omega_G\) the sheaf of invariant differentials. In the crystalline
Dieudonn\'e theory of Berthelot, Breen and Messing it is the first term of a distinguished triangle
\begin{equation}\label{eq:bbm}
 \ell_G\longrightarrow\Delta(G)_S[1]\longrightarrow\ell_{G^D}^\vee[1]\longrightarrow\ell_G[1]
\end{equation}
\cite[Prop.~3.2.10, pp.~132--133]{BBM}, where \(G^D\) is the Cartier dual. If \(G\) has height one and
\(A=F_S^*\omega_G\), both cohomology sheaves of \(W=\Delta(G)_S[1]\) are canonically \(A\)
(\IIA, Proposition~\tn{prop:ch04-ec-bbm-height-one} (p.~\tp{prop:ch04-ec-bbm-height-one}), from
\cite[Cor.~4.3.11, p.~201]{BBM}; over a smooth variety, Mondal and Olsson recover from prismatic \(F\)-gauges the
crystal of the Cartier dual \(G^D\), in the form of \cite[4.3.6]{BBM} \cite[Thms.~1.4 and~1.6]{MondalOlsson2026}). The tome classifies height-one groups over any base by crystalline data
whose middle term is the split object \(A[1]\oplus A\) (\IIA, Theorem~\tn{thm:ch04-ec-saturated-height-one}
(p.~\tp{thm:ch04-ec-saturated-height-one})), and \(W\) is of this form, compatibly with the identifications of its
cohomology, if and only if its truncation class in \(\Ext^2_S(A,A)\) vanishes (\IIA,
Proposition~\tn{prop:ch04-ec-beta-criterion} (p.~\tp{prop:ch04-ec-beta-criterion})). Over an affine base this group is
\(H^2(S,\mathcal End(A))=0\). Globally the class can be nonzero, and for groups of multiplicative type it comes from
modular representation theory.

\paragraph{Groups of multiplicative type.} Let \(\Gamma\) be a finite group and \(V\) a finite-dimensional
\(\FF_p[\Gamma]\)-module. For a finite \'etale \(\Gamma\)-torsor \(Y\to S\) put
\[
 M=Y\times^\Gamma V,\qquad E=M\otimes_{\FF_p}\OO_S,\qquad G=D(M)=\mathcal Hom(M,\mathbf G_m).
\]
Thus \(M\) is an \'etale local system of \(\FF_p\)-vector spaces, and \(G\) is finite locally free of height one,
\'etale locally isomorphic to \(\mu_p^{d}\) with \(d=\dim V\). The cotangent complex of a group of multiplicative type
is given by its character sheaf \cite[App.~B, Prop.~B.4, pp.~33--34]{BerghRydh2019}:
\(\ell_G\simeq M\otimes^{\mathbf L}_{\Z}\OO_S\) (\IIA, Lemma~\tn{lem:ch04-multiplicative-colie}
(p.~\tp{lem:ch04-multiplicative-colie})). Both cohomology sheaves of \(\ell_G\) are \(E\), and its truncation triangle
\begin{equation}\label{eq:xi}
 E[1]\longrightarrow\ell_G\longrightarrow E\xrightarrow{\ \xi\ }E[2],\qquad
 \xi\in\Ext^2_S(E,E)=H^2(S,\mathcal End(E)),
\end{equation}
splits if and only if \(\xi=0\). Explicitly, a presentation \(0\to L\to P\to V\to0\) with \(P\) a finitely generated
free \(\Z[\Gamma]\)-module (so that \(L\) is a lattice) descends to a two-term complex
\([L_S\otimes\OO_S\to P_S\otimes\OO_S]\) that represents \(\ell_G\) together with its descent data. Since \(G^D=M\) is
\'etale, \(\ell_{G^D}=0\), and \eqref{eq:bbm} identifies \(W\) with \(\ell_G\): for these groups the truncation class
of \(W\) is \(\xi\).

\paragraph{The representation class.} Reducing the presentation modulo \(p\) gives an exact sequence of
\(\FF_p[\Gamma]\)-modules
\begin{equation}\label{eq:four}
 0\longrightarrow V\xrightarrow{\ \iota\ }L/pL\longrightarrow P/pP\longrightarrow V\longrightarrow0,\qquad
 \iota(\bar x)=px\bmod pL,
\end{equation}
where \(x\in P\) lifts \(\bar x\in V\). Its class \(\kappa_V\in\Ext^2_{\FF_p[\Gamma]}(V,V)=H^2(\Gamma,\End V)\) does
not depend on the presentation.

\begin{lemma}[\IIA, Lemma~\tn{lem:ch04-character-lift-obstruction} (p.~\tp{lem:ch04-character-lift-obstruction})]\label{lem:lift}
\(\kappa_V=0\) if and only if \(V\) lifts to a \(\Z/p^2[\Gamma]\)-module that is free of rank \(\dim V\) over
\(\Z/p^2\).
\end{lemma}

\begin{proof}
As \(P/pP\) is projective, \(\kappa_V=0\) exactly when \(\iota\) has an \(\FF_p[\Gamma]\)-linear retraction \(h\).
Given \(h\), the module \(E_2=(V\oplus P)/\{(h(\bar y),-y):y\in L\}\) satisfies \(p\cdot[(0,x)]=[(\bar x,0)]\) for
\(x\in P\); so \(pE_2=V\), \(E_2/V\simeq V\) and \(p^2E_2=0\), and \(E_2\) is a free lift of \(V\) over \(\Z/p^2\).
Conversely, a map \(P\to E_2\) lifting \(P\to V\) sends \(L\) into \(pE_2\simeq V\), which gives a retraction.
\end{proof}

Lemma~\ref{lem:lift} is the familiar \(\Ext^2\) obstruction to a flat lift across a square-zero thickening, here
\(\Z/p^2[\Gamma]\to\FF_p[\Gamma]\); Tags~08L8 and~08VR of \cite{Stacks} state it for modules on ringed spaces, and the
proof above is the same argument over the group ring.

\begin{lemma}[\IIA, Proposition~\tn{prop:ch04-colie-torsor-realization} and
Lemma~\tn{lem:ch05-colie-surface-edge}]\label{lem:edge}
Let \(k\) be an algebraically closed field of characteristic \(p\) and \(Y\to S\) a finite \'etale \(\Gamma\)-torsor of
\(k\)-schemes, with \(Y\) connected and projective, \(H^0(Y,\OO_Y)=k\) and \(H^1(Y,\OO_Y)=0\). The associated-bundle
construction gives an injective map \(H^2(\Gamma,\End V)\otimes k\to H^2(S,\mathcal End(E))\) sending \(\kappa_V\) to
\(\xi\), up to a fixed sign. If also \(H^2(Y,\OO_Y)=0\), the map is bijective.
\end{lemma}

\begin{proof}
The Cartan--Leray spectral sequence of the torsor,
\[E_2^{a,b}=H^a\bigl(\Gamma,\End(V)\otimes H^b(Y,\OO_Y)\bigr)\Longrightarrow H^{a+b}(S,\mathcal End(E)),\]
has \(E_2^{0,1}=0\), so \(E_2^{2,0}\) injects into \(H^2\), and fills it when \(E_2^{1,1}=E_2^{0,2}=0\). The exact
associated-bundle functor carries \eqref{eq:four}\(\otimes k\) to the four-term sequence of the two-term model of
\(\ell_G\), and on classes it is this edge map.
\end{proof}

\begin{theorem}[\IIA, Theorem~\tn{thm:ch05-colie-surface} and Corollary~\tn{cor:ch05-colie-curves}
(p.~\tp{thm:ch05-colie-surface})]\label{thm:surface}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If \(V\) has no free lift to \(\Z/p^2\), there are an algebraically closed field \(k\) of characteristic \(p\), a
smooth connected projective surface \(S\) over \(k\) and a connected finite \'etale \(\Gamma\)-torsor \(Y\to S\) for
which \(\ell_{D(M)}\not\simeq E[1]\oplus E\).
\item On every smooth projective curve over a field of characteristic \(p\), \(\ell_{D(M)}\simeq E[1]\oplus E\) for
every such local system, whether or not \(V\) lifts.
\end{enumerate}
\end{theorem}

\begin{proof}
On a curve \(H^2(S,\mathcal End(E))=0\), which gives (b). For (a), let \(m=|\Gamma|\) and
\(W_0=\FF_p[\Gamma]^{\oplus8}\); \(\Gamma\) acts freely on \(\mathbf P(W_0)\) outside a closed set of codimension at least
eight, as each element of order \(a>1\) has eigenspaces of codimension at least \(8m(1-1/a)\). The coefficients of the
universal norm \(\prod_{g\in\Gamma}\bigl(\sum_ia_i(gx)_i\bigr)\) span an invariant base-point-free linear system of degree
\(m\) that separates first-order jets on the free locus, so a generic complete intersection of \(8m-3\) of its members
is a smooth connected surface \(Y\) with free \(\Gamma\)-action, and the Koszul resolution gives \(H^0(Y,\OO_Y)=k\) and
\(H^1(Y,\OO_Y)=0\) (\IIA, Lemma~\tn{lem:ch05-colie-norm-complete-intersections}
(p.~\tp{lem:ch05-colie-norm-complete-intersections})). This is the construction of Godeaux and Serre \cite{Serre1958} in
the form of Kothari \cite[Thm.~3.3, Props.~3.4--3.5 and Cor.~3.7, pp.~347--351]{Kothari2026}; see also
\cite[\S6]{AntieauBhattMathew2021}. The quotient \(S=Y/\Gamma\) is a smooth connected projective surface and \(Y\to S\)
is a connected finite \'etale torsor. By Lemma~\ref{lem:lift}, \(\kappa_V\ne0\); it stays nonzero in
\(H^2(\Gamma,\End V)\otimes k\), and Lemma~\ref{lem:edge} gives \(\xi\ne0\).
\end{proof}

Dimension two is thus the least in which the obstruction appears. The next result finds the least rank. Lifting a
representation to \(\Z/p^2\) is a question about the reduction map of general linear groups.

\begin{theorem}[\IIA, Proposition~\tn{prop:ch05-general-linear-sections} and Theorem~\tn{thm:ch05-colie-minimum-rank}
(pp.~\tp{prop:ch05-general-linear-sections}--\tp{thm:ch05-colie-minimum-rank})]\label{thm:rank}
Let \(r(p)=4\), \(3\) or \(2\) according as \(p=2\), \(p=3\) or \(p\geq5\).
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The reduction map \(\GL_d(\Z/p^2)\to\GL_d(\FF_p)\) has a homomorphic section exactly for \(d=1\) and for
\((d,p)=(2,2)\), \((3,2)\) and \((2,3)\).
\item If every stalk of \(M\) has rank less than \(r(p)\), then \(\ell_{D(M)}\) splits, on every scheme of characteristic \(p\). On a smooth connected projective
surface over an algebraically closed field there is a local system of rank \(r(p)\), with monodromy
\(\GL_{r(p)}(\FF_p)\), for which it does not split.
\end{enumerate}
\end{theorem}

Part~(a) is known: Singla states it \cite[\S1]{Singla2010}, citing Sah \cite[p.~22]{Sah1977} and Ginosar
\cite{Ginosar2001}, and Stasinski \cite[\S6]{Stasinski2021} recalls that Sah proved the corresponding statement for
\(\mathrm{SL}_n(\Z/p^2)\) \cite[Thm.~7]{Sah1974} and sketched an argument for \(\GL_n\) over \(W_2(\FF_q)\)
\cite[Prop.~0.3]{Sah1977}. Part~(b) is the new result; the proof of~(a) below follows the tome.

\begin{proof}
(b) follows from (a). In rank \(d<r(p)\), a section applied to the \(\GL_d(\FF_p)\)-torsor of frames of \(M\) lifts
\(M\) to a local system of free \(\Z/p^2\)-modules: the tautological representation lifts, so its class vanishes, and
\(\xi\), its image under the associated-bundle construction for the frame torsor, vanishes too. This works on any
scheme, rank stratum by rank stratum. In rank \(r(p)\) the tautological representation of
\(\GL_{r(p)}(\FF_p)\) does not lift, a lift being the same as a section, and Theorem~\ref{thm:surface} applies.

For (a), a section in dimension \(d\), restricted to the block-diagonal subgroup \(\GL_e\times1\), gives one in every
dimension \(e\leq d\): the off-diagonal blocks are divisible by \(p\), so their products vanish modulo \(p^2\). For
\(p\geq5\), let \(T=I+N\) with \(N=E_{12}\). A lift \(A=T+pX\) has
\(A^p=T^p+p\sum_{i=0}^{p-1}T^iXT^{p-1-i}\), and \(T^iXT^{p-1-i}=X+iNX+(p-1-i)XN+i(p-1-i)NXN\). The sums over \(i\)
of \(1\), \(i\), \(p-1-i\) and \(i(p-1-i)\) are divisible by \(p\) when \(p\geq5\), so \(A^p=I+pN\ne I\): no lift of
\(T\) has order \(p\). This argument is classical; Stasinski gives it, crediting the idea to Y.~de~Cornulier, in
\cite[\S6, Thm.~6.2 and Rem.~6.3]{Stasinski2021}. For \(p=3\) the commuting transvections \(I+E_{12}\) and \(I+E_{13}\) of
order three have no commuting lifts of order three, as Merkurjev and Scavia show \cite[Claim~5.4]{MerkurjevScavia2026}
(also \cite[Prop.~5.1, p.~6]{KhareMerkurjev2026}), and for \(p=2\) neither do the four commuting involutions with
nilpotent parts \(E_{13},E_{14},E_{23},E_{24}\); in both cases the relations, divided by \(p\), are linear equations in
the corrections and are inconsistent (\IIA, p.~\tp{prop:ch05-general-linear-sections}). The sections are explicit:
Teichm\"uller lifts for \(d=1\), and explicit subgroups of \(\GL_2(\Z/4)\), \(\mathrm{SL}_3(\Z/4)\) and
\(\GL_2(\Z/9)\), of orders \(6\), \(168\) and \(48\), mapping isomorphically onto \(\GL_d(\FF_p)\).
\end{proof}

\begin{theorem}[\IIA, Theorems~\tn{thm:ch04-global-beta-counterexample} and~\tn{thm:ch04-colie-p2-global}
(pp.~\tp{thm:ch04-global-beta-counterexample} and~\tp{thm:ch04-colie-p2-global})]\label{thm:bbm}
Over every algebraically closed field of characteristic \(p\geq5\), respectively \(p=2\), there are a smooth connected
projective threefold \(S\) and a finite locally free height-one group \(G\) over \(S\) of multiplicative type, of rank
\(p^2\), respectively of rank \(16\) and \'etale locally isomorphic to \(\mu_2^4\), such that neither \(\ell_G\) nor the middle
complex \(W=\Delta(G)_S[1]\) of \eqref{eq:bbm} is isomorphic to the direct sum of its cohomology sheaves.
\end{theorem}

\begin{proof}
For \(p\geq5\) take \(\Gamma=C_p=\langle\sigma\rangle\) and the Jordan block \(V=\FF_p[C_p]/(\sigma-1)^2\): its
generator \(J=1+N\) has no lift of order \(p\) by the computation above (Khare and Merkurjev
\cite[Prop.~3.1, Cor.~3.2, pp.~3--4]{KhareMerkurjev2026} give the integral obstruction and credit the cyclic case to
Khare and Larsen); the tome also computes \(\kappa_V\) itself, which is \(-u\ne0\) in
\(\Ext^2_{k[u]/(u^p)}(V,V)=V\), \(u=\sigma-1\) (\IIA, Proposition~\tn{prop:ch04-cyclic-jordan-colie-obstruction}
(p.~\tp{prop:ch04-cyclic-jordan-colie-obstruction})). The group \(C_p\) acts on \(\mathbf P(k[C_p])=\mathbf P^{p-1}\)
with a single fixed point, of codimension \(p-1\geq4\), and Kothari's construction \cite[Prop.~3.4, pp.~347--348]{Kothari2026}
gives a smooth complete intersection threefold \(Y\subset\mathbf P^{p-1}\) on which \(C_p\) acts freely, with
\(H^1(Y,\OO_Y)=H^2(Y,\OO_Y)=0\). For \(p=2\) take \(\Gamma=C_2\times C_2\) acting on \(k^4\) by
\[
 T_1=\begin{pmatrix}I_2&I_2\\0&I_2\end{pmatrix},\qquad
 T_2=\begin{pmatrix}I_2&C\\0&I_2\end{pmatrix},\qquad
 C=\begin{pmatrix}0&1\\1&1\end{pmatrix}
\]
\cite[Prop.~4.1, pp.~4--5]{KhareMerkurjev2026}. Lifts \(T_i+2A_i\) with
\(A_i=\bigl(\begin{smallmatrix}P_i&Q_i\\R_i&S_i\end{smallmatrix}\bigr)\) that are commuting involutions would satisfy,
modulo \(2\), \(R_i=0\), \(S_1=I+P_1\), \(S_2=I+C^{-1}P_2C\) and \(S_2+P_2+P_1C+CS_1=0\); hence
\(I+C+(C^{-1}P_2C+P_2)+(P_1C+CP_1)=0\), whose trace is \(1=0\). The group acts on
\(\mathbf P(k[\Gamma]\oplus k[\Gamma])=\mathbf P^7\) freely outside a set of codimension four, and Kothari's
construction again gives a free smooth threefold with \(H^1=H^2=0\). In both cases Lemma~\ref{lem:edge} gives
\(\xi\ne0\) on \(S=Y/\Gamma\), and \(W\simeq\ell_G\) because \(G^D=M\) is \'etale.
\end{proof}

Since \(W\simeq\ell_G\) for every group of the form \(D(M)\), Theorems~\ref{thm:surface} and~\ref{thm:rank} also show
that the middle complex of a height-one group fails to split on suitable surfaces, already in the ranks \(r(p)\). The
obstruction is invisible locally and on curves: it lives in coherent cohomology of degree two, and it is exactly the
image of the class that keeps the monodromy representation from lifting to \(\Z/p^2\).
\section{\texorpdfstring{\(p\)}{p}-divisible groups from Hodge filtrations over a complete base}\label{sec:hodge}

Fix a prime \(p\) and a commutative ring \(A\) for which \(A\to\varprojlim_NA/p^NA\) is an isomorphism; no Noetherian
or bounded-torsion hypothesis is made. Put \(A_N=A/p^NA\). On \(pA_N\) the canonical divided powers
\(\gamma_m(pa)=p^ma^m/m!\) are well defined even when \(A\) has \(p\)-torsion (\cite[Tag~07GN]{Stacks};
\IIA, Theorem~\tn{thm:pd-canonical-weight} (p.~\tp{thm:pd-canonical-weight})). For a \(p\)-divisible group \(G_0\) over \(A_1\), evaluate its contravariant
Dieudonn\'e crystal \(\mathbb D\) \cite[Thm.~3.3.3, Cor.~3.3.5, Thm.~3.3.10, pp.~141--146]{BBM} on these thickenings
and put
\[
 P_A(G_0)=\varprojlim_N\mathbb D(G_0)_{(A_1,A_N)},
\]
a finite projective \(A\)-module \cite[Lemma~2.14, pp.~2221--2222]{Lau2014}. Let \(\mathcal H(A)\) be the category of
pairs \((G_0,F)\), where \(F\subset P_A(G_0)\) is a direct summand reducing to the Hodge submodule \(\omega_{G_0}\); a
morphism \((G_0,F_G)\to(H_0,F_H)\) is a homomorphism \(f_0\colon G_0\to H_0\) with \(\mathbb D(f_0)(F_H)\subseteq F_G\).
A \(p\)-divisible group \(G\) over \(A\) gives the summand \(\omega_G\subset P_A(G_{A_1})\) of its Hodge filtrations,
and so a functor
\[
 \Phi_A\colon\BT(A)\longrightarrow\mathcal H(A),\qquad G\longmapsto(G_{A_1},\omega_G)
\]
(\IIA, Definition~\tn{def:ch05-hodge-pairs} (p.~\tp{def:ch05-hodge-pairs})).

\begin{theorem}[\IIA, Theorem~\tn{thm:ch05-complete-reconstruction} (p.~\tp{thm:ch05-complete-reconstruction})]\label{thm:hodge}
The functor \(\Phi_A\) is faithful, and fully faithful after inverting \(p\). It is fully faithful if and only if
\(p\geq3\), or \(p=2\) and \(2A=0\). For odd \(p\) it is an equivalence \(\BT(A)\simeq\mathcal H(A)\). For \(p=2\) the
cokernel of \(\Hom_A(G,H)\to\Hom_{\mathcal H(A)}(\Phi_AG,\Phi_AH)\) is killed by \(2\) for all \(G,H\).
\end{theorem}

The statement after inverting \(p\) is Grothendieck's, from his address at the Nice congress
\cite[\S5, pp.~434--435]{Grothendieck1971}. For odd \(p\) the equivalence is the complete-base form of
Grothendieck--Messing deformation theory, also stated by Graham, van~Hoften and Howe
\cite[\S2.2.10, with the setting of \S1.2]{GrahamVanHoftenHowe2026}. What is new is the exact integral criterion: at
\(p=2\) everything survives up to a factor two, and the factor cannot be removed on any complete base with \(2A\ne0\).
The reason is that the canonical divided powers on \(2\Z_2\) are not nilpotent.

\begin{proof}
\emph{Divided powers.} For odd \(p\), \(v_p(p^m/m!)=m-v_p(m!)\geq m/2\), so every divided-power monomial of weight at
least \(2N\) in \(pA_N\) vanishes: the divided powers of \(A_N\to A_1\) are nilpotent. For \(p=2\) they are not
(\(\gamma_{2^r}(2)\) has valuation one in \(\Z_2\) for every \(r\)), but on \(4A_N\) one has
\(v_2(4^m/m!)=m+s_2(m)\geq m\), with \(s_2\) the binary digit sum, so the divided powers of \(A_N\to A_2\) are nilpotent.

\emph{Deformation theory.} Over a thickening with nilpotent divided powers, lifts of a \(p\)-divisible group correspond
to lifts of its Hodge filtration, and homomorphisms between lifts to filtration-preserving maps
\cite[Ch.~V, Thm.~1.6]{Messing1972}, in the form compared with the crystal of Berthelot, Breen and Messing in
\cite[Rem.~2.6]{Lau2010}; the local liftability this requires is Grothendieck's theorem as presented by Illusie
\cite[Thm.~4.4(a),(f), pp.~171--172]{Illusie1985}. Reduction gives an equivalence
\(\BT(A)\simeq\varprojlim_N\BT(A_N)\), compatible identifications included (\cite[Lemma~2.15]{Lau2014};
\IIA, Lemma~\tn{lem:ch05-complete-effectivity} (p.~\tp{lem:ch05-complete-effectivity})). For odd \(p\), deformation theory applied to every \(A_N\to A_1\) makes the
lifts of a pair, and their transition identifications, unique, and this gives the equivalence.

\emph{Faithfulness.} Factor \(A_N\to A_1\) through the maps \(A_j\to A_{j-1}\), whose kernels \(I\) satisfy
\(I^2=pI=0\). Across each, reduction of homomorphisms is injective, with cokernel killed by \(p\)
(\cite[Lemmas~3.2--3.4]{Lau2014}; \IIA, Theorem~\tn{thm:ch04-square-zero-hom} (p.~\tp{thm:ch04-square-zero-hom})). A homomorphism that vanishes over \(A_1\)
therefore vanishes over every \(A_N\), hence over \(A\).

\emph{The prime two.} Let \(f_0\) be a morphism of Hodge pairs. The same theorem across \(A_2\to A_1\) gives
\(f_2\colon G_{A_2}\to H_{A_2}\) reducing to \(2f_0\). For \(N\geq2\), the morphism
\((\Spec A_1,\Spec A_N,2A_N)\to(\Spec A_2,\Spec A_N,4A_N)\) of the crystalline site identifies the value of the crystal
on \((A_2,A_N)\) with \(P_A(G_{A_1})/2^N\), and under this identification \(\mathbb D(f_2)=2\,\mathbb D(f_0)\), which
preserves the Hodge submodules. Deformation theory for the nilpotent divided powers on \(4A_N\) lifts \(f_2\) uniquely
to \(G_{A_N}\to H_{A_N}\); uniqueness makes the lifts compatible, and effectivity gives a homomorphism over \(A\)
reducing to \(2f_0\). After inverting \(p\), a morphism of Hodge pairs becomes integral once its denominator and the
defect of its filtration are cleared (\IIA, Lemma~\tn{lem:ch05-rational-pair-hom} (p.~\tp{lem:ch05-rational-pair-hom}));
at \(2\) one multiplies once more by \(2\). Finally, if \(p=2\) and \(2A=0\), then \(A=A_1\) and full faithfulness is
immediate. The converse is the following proposition.
\end{proof}

\begin{proposition}[\IIA, Proposition~\tn{prop:ch05-dyadic-obstruction} (p.~\tp{prop:ch05-dyadic-obstruction})]\label{prop:dyadic}
If \(A\) is separated and complete for the \(2\)-adic topology and \(2A\ne0\), there are two ordinary \(2\)-divisible
groups of height two over \(A\), base changes of groups over \(\Z_2\), and a morphism of their Hodge pairs that is not
the reduction of a homomorphism.
\end{proposition}

\begin{proof}
For \(q\in\Z_2^\times\) let \(T_q\) be the Kummer \(2\)-divisible group, with
\[
 T_q[2^n]=\coprod_{0\leq i<2^n}\Spec\Z_2[x]/(x^{2^n}-q^i),\qquad
 (i,x)+(j,y)=\bigl(i+j-2^nc,\;xyq^{-c}\bigr),
\]
where \(c=\lfloor(i+j)/2^n\rfloor\),
and transitions \((i,x)\mapsto(2i,x)\): an extension of \(\QQ_2/\Z_2\) by \(\mu_{2^\infty}\), split when \(q=1\)
(\IIA, Lemma~\tn{lem:ch04-square-zero-kummer-family} (p.~\tp{lem:ch04-square-zero-kummer-family})). Howe gives this
construction over an arbitrary ring \cite[\S3.2, Lemma~3.2.1]{Howe2020}, crediting Katz and Mazur
\cite[\S8.7]{KatzMazur1985}. As \(-1\equiv1\) modulo \(2\), the groups \(T_1\) and \(T_{-1}\) have the same reduction,
the split group. Squaring, \(v(i,x)=(i,x^2)\), is a homomorphism \(T_{-1}\to T_1\): it respects the equations because
\((x^2)^{2^n}=(-1)^{2i}=1\), and it removes the carry factor. On the common special fibre it is multiplication by \(2\)
on \(\mu_{2^\infty}\) and the identity on \(\QQ_2/\Z_2\), so on the period module
\(P=\Z_2e_m\oplus\Z_2e_e\) of that fibre \(\mathbb D(v)=\operatorname{diag}(2,1)\). The Hodge line of \(T_1\) is
\(F_1=\Z_2e_m\), and functoriality puts \(2e_m\) in the Hodge line \(F_{-1}\) of \(T_{-1}\). Since \(P/F_{-1}\) is
torsion free, \(e_m\in F_{-1}\), so \(F_{-1}=F_1\). This survives base change to \(A\); hence the identity of the common
special fibre is a morphism of Hodge pairs from \(\Phi_A(T_{1,A})\) to \(\Phi_A(T_{-1,A})\).

Suppose a homomorphism \(T_{1,A}\to T_{-1,A}\) lifts it, and apply it to the section \((1,1)\) of \(T_1[2]\). The image
lies in the component \(i=1\): the idempotent of the component \(i=0\) reduces to zero, so it lies in
\(2A\subseteq\operatorname{Jac}(A)\) and vanishes. Its coordinate \(r\in A\) satisfies \(r^2=-1\) and \(r\equiv1\)
modulo \(2A\). Writing \(r=1+2b\) gives \(0=r^2+1=2(1+2b+2b^2)\), and \(1+2b+2b^2\) is a unit, so \(2=0\) in \(A\),
a contradiction.
\end{proof}
\section{Cartier descent over the image ring of Frobenius}\label{sec:cartier}

Fix a prime \(p\) and a homomorphism \(A\to B\) of commutative rings killed by \(p\). Put \(B'=B\otimes_{A,F_A}A\), let
\(F\colon B'\to B\), \(b\otimes a\mapsto b^pa\), be the relative Frobenius, and let \(\Lambda=F(B')=A[B^p]\subset B\)
be its image. A \emph{\(p\)-basis} of \(B\) over \(\Lambda\) is a family \((x_i)_{i\in I}\) such that the monomials
\(x^\alpha=\prod_ix_i^{\alpha_i}\), with \(0\leq\alpha_i<p\) and finitely many \(\alpha_i\ne0\), form a basis of the
\(\Lambda\)-module \(B\) (\IIA, Definition~\tn{def:ch03-ct-p-basis} (p.~\tp{def:ch03-ct-p-basis})). Then
\(\Omega^1_{B/A}=\Omega^1_{B/\Lambda}\) is free on the \(\dd x_i\), and the dual derivations \(D_i\) are commuting
\(\Lambda\)-linear operators with \(D_i^p=0\).

For a smooth morphism \(X\to S\), Cartier's theorem identifies quasi-coherent modules on the Frobenius twist
\(X^{(p/S)}\) with quasi-coherent \(\OO_X\)-modules carrying an integrable connection of \(p\)-curvature zero
\cite[Thm.~5.1, pp.~190--191]{Katz1970}. Cartier proved it over a field, for a restricted Lie algebra of derivations of
finite rank \cite[Prop.~3, p.~194]{Cartier1958}, and Ogus and Vologodsky obtain it from the splitting, by
\(F_{X/S*}\OO_X\), of the Azumaya algebra of differential operators restricted to the zero section
\cite[Rem.~2.2]{OgusVologodsky2007}. The tome proves it over the image ring, for every module; in \'etale
coordinates \(B'\) is \(\Lambda\) and the coordinates are a finite \(p\)-basis, so the smooth case follows
(\IIA, Theorem~\tn{thm:ch03-ct-smooth-descent} (p.~\tp{thm:ch03-ct-smooth-descent})). The image ring is the right ring of
constants: \(F\) need not be injective, and \(\Lambda\) need not be reduced. For \(A=\FF_p\) and
\(B=\FF_p[\epsilon]/(\epsilon^p)\), the map \(\Spec B\to\Spec\FF_p\) is finite free and universally open, \(B'\) is not
reduced, \(F\) has kernel \((\epsilon')\) and \(\Lambda=\FF_p\), and \(\epsilon\) is a \(p\)-basis
(\IIA, Counterexample~\tn{ex:ch03-ct-nonreduced} (p.~\tp{ex:ch03-ct-nonreduced})). For \(A=\FF_p[t]/(t^2)\) and
\(B=A[x]\), \(\Lambda=A[x^p]\) is not reduced and \(x\) is a \(p\)-basis.

Suppose now that the \(p\)-basis is finite, \(I=\{1,\dots,n\}\), put \(q=p^n\) and \(a_i=x_i^p\in\Lambda\), and let
\(\mathscr D_0\) be the \(\Lambda\)-algebra with generators \(X_i,T_i\) and relations
\[
 [X_i,X_j]=[T_i,T_j]=0,\qquad[T_i,X_j]=\delta_{ij},\qquad X_i^p=a_i,\qquad T_i^p=0.
\]

\begin{theorem}[\IIA, Theorem~\tn{thm:ch03-ct-matrix-algebra} (p.~\tp{thm:ch03-ct-matrix-algebra})]\label{thm:matrix}
Multiplication by \(x_i\) and differentiation by \(D_i\) induce an isomorphism
\(\mathscr D_0\xrightarrow{\sim}\End_\Lambda(B)\simeq\Mat_q(\Lambda)\).
\end{theorem}

\begin{proof}
The operators satisfy the relations, which gives \(\rho\colon\mathscr D_0\to\End_\Lambda(B)\), and the \(q^2\) words
\(X^\alpha T^\beta\) with \(0\leq\alpha_i,\beta_i<p\) span \(\mathscr D_0\). In \(\mathscr D_0\) put
\[
 P_i=\sum_{j=0}^{p-1}\frac{(-1)^j}{j!}X_i^jT_i^j,\qquad P=\prod_{i=1}^nP_i,\qquad
 E_{\alpha\beta}=\frac1{\beta!}X^\alpha PT^\beta,
\]
with \(\beta!=\prod_i\beta_i!\), a unit. For \(0\leq e<p\),
\(\rho(P_i)(x_i^e)=\sum_{j=0}^e(-1)^j\binom ej\,x_i^e\), which is \(1\) for \(e=0\) and \(0\) otherwise; as the \(D_i\)
are \(\Lambda\)-linear, \(\rho(P)\) extracts the coefficient of \(x^0\). Hence \(\rho(E_{\alpha\beta})(x^\gamma)=
\delta_{\beta\gamma}x^\alpha\): these are the matrix units, and \(\rho\) is onto. The composite
\(\Lambda^{q^2}\to\mathscr D_0\to\End_\Lambda(B)\simeq\Lambda^{q^2}\) is then a surjective endomorphism of a finite
free module, hence bijective, and \(\rho\) is injective.
\end{proof}

\begin{theorem}[\IIA, Theorem~\tn{thm:ch03-ct-image-descent} (p.~\tp{thm:ch03-ct-image-descent})]\label{thm:descent}
The functor \(N\mapsto(B\otimes_\Lambda N,\nabla^{\mathrm{can}})\), \(\nabla^{\mathrm{can}}(b\otimes n)=(1\otimes
n)\otimes\dd b\), is an equivalence from the category of all \(\Lambda\)-modules to that of all \(B\)-modules with an
integrable \(A\)-connection of \(p\)-curvature zero. Its inverse is the module of horizontal elements.
\end{theorem}

\begin{proof}
The canonical connection is integrable, and on a derivation \(\xi\) it acts by \(\xi\otimes1\), so its \(p\)-curvature
\((\xi\otimes1)^p-\xi^{[p]}\otimes1\) vanishes. Conversely, let \(M\) carry an integrable connection of \(p\)-curvature
zero and put \(N_i=\nabla_{D_i}\). Then \([N_i,N_j]=0\), \([N_i,x_j]=\delta_{ij}\) and \(N_i^p=\nabla_{D_i^{[p]}}=0\),
so \(M\) is a \(\mathscr D_0\)-module with \(T_i\mapsto N_i\). As \(T_iP=0\) in \(\mathscr D_0\) and \(P\) fixes every
element killed by all \(T_i\), the image \(PM\) is the module \(M^\nabla\) of horizontal elements. The multiplication
\(\mu\colon B\otimes_\Lambda M^\nabla\to M\) has the finite Taylor inverse
\[
 m\longmapsto\sum_{0\leq\alpha_i<p}x^\alpha\otimes\frac1{\alpha!}PN_1^{\alpha_1}\cdots N_n^{\alpha_n}m :
\]
composing with \(\mu\) gives \(\sum_\alpha E_{\alpha\alpha}m=m\), and the Leibniz rule gives
\(\frac1{\alpha!}PN^\alpha(bn)=b_\alpha n\) for \(b=\sum_\gamma b_\gamma x^\gamma\) and \(n\) horizontal. So \(\mu\)
is an isomorphism compatible with the connections. For a \(\Lambda\)-module \(N\), the horizontal elements of
\(B\otimes_\Lambda N\) are \(1\otimes N\), each positive exponent being detected by a derivative with invertible
coefficient; horizontal maps are determined by their restriction to horizontal elements, and every \(\Lambda\)-linear
map extends.
\end{proof}

The projector \(P\) and the finite Taylor inverse are Katz's \cite[(5.1.2)--(5.1.6), p.~191]{Katz1970}. Seshadri, in the
proof of his Th\'eor\`eme~1 \cite[pp.~6-08--6-09]{Seshadri1959}, shows that multiplications and derivations span
\(\End_\Lambda(B)\) when \(\Lambda\) is a Noetherian local domain, by ordering the monomials so that the matrix of the
operators \(D^\alpha\) on them is triangular with invertible diagonal. The tome carries these arguments out over an
arbitrary ring of constants. Theorem~\ref{thm:matrix} needs the \(p\)-basis to be finite: for
\(B=\FF_p[x_1,x_2,\dots]\) a finite expression in the \(x_i\) and \(D_i\) commutes with multiplication by every \(x_j\)
it does not involve, and the projection onto the constant coefficient commutes with none of them (\IIA, \S\tn{subsec:ch03-ct-infinite-boundary}
(p.~\tp{subsec:ch03-ct-infinite-boundary})).
\section{A genus-two Jacobian that is not a product}\label{sec:genus2}

An abelian surface isogenous to a product of elliptic curves, even by an \'etale isogeny that is an isomorphism on formal
groups, need not be such a product. The tome gives an explicit Jacobian over \(\overline{\FF}_3\). The underlying fact is
classical: when \(E\) and \(F\) are not isogenous, every line bundle on \(E\times F\) is an exterior product, so the
product polarization is the only principal polarization and \(E\times F\) is not a Jacobian. Which products of two
elliptic curves are Jacobians has been studied since Hayashida and Nishi \cite{HayashidaNishi1965}; see Kani
\cite{Kani2014,Kani2016}.

\begin{lemma}[\IIA, Lemma~\tn{ch05-genus2-mixed-theta-obstruction} (p.~\tp{ch05-genus2-mixed-theta-obstruction})]\label{lem:theta}
Over an algebraically closed field of characteristic \(p>0\), the Jacobian of a smooth projective curve of genus two and
\(p\)-rank one is not isomorphic, even as an unpolarized abelian variety, to a product of elliptic curves.
\end{lemma}

\begin{proof}
The \(p\)-rank is additive on products and invariant under isogeny: an isogeny \(\alpha\colon A\to B\) gives
\(p^{rf(A)}\leq\deg(\alpha)\,p^{rf(B)}\) for all \(r\), and there is an isogeny back
\cite[\S8, Prop.~8.1 and Thm.~8.2]{MilneAV}. So if \(\Jac(C)\simeq E\times F\), then one factor, say \(E\), is ordinary
and \(F\) is supersingular \cite[Thm.~V.3.1]{Silverman2009}, and \(\Hom(E,F)=\Hom(F,E)=0\). For a line bundle \(L\) on
\(E\times F\), normalize \(R=L\otimes\mathrm{pr}_E^*L_E^{-1}\otimes\mathrm{pr}_F^*L_F^{-1}\) with \(L_E,L_F\) the
restrictions to the axes. The classes of \(R|_{\{e\}\times F}\) define a morphism \(E\to\operatorname{Pic}^0(F)\simeq F\)
sending \(0\) to \(0\), a homomorphism by rigidity \cite[Cor.~2.2]{MilneAV}, hence zero; by the seesaw principle
\cite[Thm.~5.1]{MilneAV}, \(L\simeq\mathrm{pr}_E^*L_E\otimes\mathrm{pr}_F^*L_F\). Transport the theta line
bundle of \(\Jac(C)\) to \(E\times F\): it gives a principal polarization, so \(L_E\) and \(L_F\) are ample of degree
one, a line bundle of degree \(d\) on an elliptic curve having polarization of degree \(d^2\) \cite[Thm.~13.3]{MilneAV}.
Its unique effective divisor is then \((\{e\}\times F)+(E\times\{f\})\), which is reducible, whereas the theta divisor of
a genus-two Jacobian is the image of the curve, hence irreducible \cite[Props.~2.3 and 6.1, Thm.~6.6]{MilneJV}.
\end{proof}

\begin{proposition}[\IIA, Proposition~\tn{ch05-genus2-mixed-explicit} (p.~\tp{ch05-genus2-mixed-explicit})]\label{prop:genus2}
Over \(k=\overline{\FF}_3\), let \(C\) be the smooth projective model of \(y^2=x^6-x^4-1\), and let \(E\colon
Y^2=u^3-u^2-1\) and \(F\colon Z^2=1-t-t^3\), with their points at infinity as origins. Then \(E\) is ordinary, \(F\) is
supersingular, \(C\) has genus two, and there is an \'etale isogeny \(\Psi\colon\Jac(C)\to E\times F\) inducing an
isomorphism \(\widehat{\Jac(C)}\simeq\widehat E\times\widehat F\) of formal groups. Nevertheless \(\Jac(C)\) is not
isomorphic to any product of elliptic curves.
\end{proposition}

\begin{proof}
In characteristic three \(f=x^6-x^4-1\) has derivative \(-x^3\) and \(f(0)=-1\), so \(f\) is square-free; at infinity
\(w^2=1-s^2-s^6\) with \(s=1/x\), \(w=y/x^3\), so there is no branching there, and Riemann--Hurwitz gives genus two,
with regular differentials \(\omega_1=\dd x/y\) and \(\omega_2=x\,\dd x/y\). The cubics are square-free, and the
coefficients of \(u^2\) in \(u^3-u^2-1\) and of \(t^2\) in \(1-t-t^3\) are \(-1\) and \(0\); by the Hasse criterion
\cite[Thm.~V.4.1(a)]{Silverman2009}, \(E\) is ordinary and \(F\) supersingular. The maps
\(\pi_E(x,y)=(x^2,y)\) and \(\pi_F(x,y)=(x^{-2},y/x^3)\) are morphisms of degree two from \(C\) to \(E\) and \(F\),
since \((y/x^3)^2=1-x^{-2}-x^{-6}\). With the point \(P\) at infinity where \(w=1\) as base point, \(\pi_E(P)=0_E\) and \(\pi_F(P)=(0,1)\); the Albanese
property applied to \(\pi_E\) and \(\pi_F-(0,1)\) gives \(\Psi=(q_E,q_F)\). Translation preserves invariant differentials, and
\(\pi_E^*(\dd u/Y)=2\omega_2\), \(\pi_F^*(\dd t/Z)=-2\omega_1=\omega_1\). On regular differentials \(\Psi^*\) has
matrix \(\bigl(\begin{smallmatrix}0&1\\2&0\end{smallmatrix}\bigr)\), of determinant \(-2=1\) in \(k\)
\cite[Prop.~2.2]{MilneJV}. So the kernel of \(\Psi\) has zero tangent space, hence is finite and \'etale, and \(\Psi\) is an \'etale isogeny
\cite[Prop.~8.1 and the argument after Thm.~8.2]{MilneAV}; its linear term is invertible, so it induces an isomorphism of formal groups. By
Lemma~\ref{lem:theta}, \(\Jac(C)\), of \(p\)-rank \(f(E)+f(F)=1\), is not a product of elliptic curves.
\end{proof}

The example shows that neither an \'etale isogeny to a product nor the formal group determines an abelian surface up
to isomorphism.
\section{Torsion and the special character of inertia}\label{sec:torsion}

Let \(p\) be a prime and \(K\) a complete discretely valued field of characteristic zero with perfect residue
field of characteristic~\(p\), of absolute ramification index \(e=v_K(p)\). A Barsotti--Tate group \(M\) over
\(K\) lies in the \emph{filtration class} if it has a finite filtration whose graded pieces acquire good reduction
over finite separable extensions. Over a finite Galois extension \(L\) on which the graded pieces have good models
\(\mathcal G_i\), inertia \(I_{L/K}\) acts on these models by Tate's extension theorem \cite[Thm.~4,
pp.~180--181]{Tate1967}, hence on the Dieudonn\'e modules of their special fibres, and the \emph{special character}
of \(M\) is
\[
\chi_M(\sigma)=\sum_i\operatorname{Tr}\bigl(\sigma\mid D(\mathcal G_i\otimes k_L)[1/p]\bigr),\qquad
\sigma\in I_{L/K}\ \text{of order prime to }p .
\]
It does not depend on the choices, it is additive in filtrations, and it is the constant \(\operatorname{ht}(M)\)
when \(M\) has good reduction (\IIA, Lemma~\tn{lem-p2-character-independence},
p.~\tp{lem-p2-character-independence}).

Around 1969 Grothendieck defined this character and asked how much of it the finite torsion sees
\cite[scans~11--14]{GrothCote9}. When \(M\) becomes constant over \(L\), \(\chi_M\) is the Brauer character of
inertia on \({}_pM\), and he asked whether this holds in general. It does not: \(\mu_{p^\infty}\) has good
reduction, so its character is \(1\), while inertia acts on \(\mu_p\) through the Teichm\"uller lift of the
cyclotomic character modulo~\(p\). He asked whether it holds when \(\mu_p\subset K\), with a test case, two elliptic
curves with potentially good reduction and isomorphic \(p\)-torsion; beside his last formulation, which asks whether
constant \(p\)-torsion forces the character of an elliptic curve to be the constant~\(2\), he wrote ``false by
Tate''. Write \(\nu_{\min}(p,e,2)\) for the least \(\nu\geq0\) such that isomorphic \(p^{\nu+1}\)-torsion forces
equal special characters for all height-two groups of the class, over all fields as above of index \(e\) with
\(\mu_p\subset K\).

\begin{theorem}[\IIA, Theorem~\tn{thm-p2-all-wild-index-shift}, Corollary~\tn{cor-p2-index-without-cyclotomic-base}
and Proposition~\tn{prop-p2-first-level-every-nondivisible-base}
(p.~\tp{thm-p2-all-wild-index-shift})]\label{thm:index}
Let \(p\geq5\).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item If \(e=(p-1)p^vk\) with \(v\geq0\) and \(p\nmid k\), then
\[
\nu_{\min}(p,e,2)=v+\Bigl\lceil\frac{1+\log_p((p-1)k)}{2}\Bigr\rceil .
\]
The upper bound holds over every field of index \(e\), whether or not it contains \(\mu_p\); the lower bound has
witnesses over fields with residue field \(\overline{\FF}_p\) and \(\mu_p\subset K\).
\item If \(p-1\) does not divide \(e\), then over every field of index \(e\) there are two height-two groups of the
class with isomorphic \(p\)-torsion and different special characters.
\end{enumerate}
\end{theorem}

So in height two the first torsion layer never suffices, and multiplying the index by \(p\) costs exactly one
torsion level. At \(p=5\) and \(e=4\cdot5^vk\) the index is \(v+1\) for \(k=1\), \(v+2\) for \(2\leq k\leq31\) and
\(v+3\) for \(32\leq k\leq781\). In residue characteristics three and two, at the smallest indices, \(27\)-torsion
and \(16\)-torsion suffice while \(9\)-torsion and \(8\)-torsion do not (\IIA, Theorem~\tn{thm-small-synthesis},
p.~\tp{thm-small-synthesis}), and in every height and every residue characteristic some finite level suffices
(Theorem~\tn{thm-p2-all-height-finite-index}, p.~\tp{thm-p2-all-height-finite-index}).

\begin{proof}[Steps of the proof]
The proof occupies most of the tome's Chapter~6; we give its steps. \emph{Upper bound.} The given torsion
comparison first recovers the dimensions and the finite determinants. A comparison of \(p^n\)-torsion between a
group whose graded pieces have height one and a \emph{whole potentially supersingular} group, one of dimension one
whose good special fibre is connected of height two, is controlled by the exact inverse Newton polygon: it exists
exactly when \(e>p^{2n-3-v}\) (\IIA, Theorem~\tn{thm-p2-mixed-exact}, p.~\tp{thm-p2-mixed-exact}), and with
\(n=\nu+1\) the least \(\nu\) violating this inequality is the value in~(1). Two whole potentially supersingular
groups have good models over a common tame extension of degree dividing \(p^2-1\). The graph of the torsion
comparison, scaled by its coordinate minima, has a finite free Hopf algebra whose special fibre is generated by two
primitive functions. Their Frobenius chains are graded by the scaling action, and equality of the reduced leading
kernels forces an exact relation between Frobenius powers; the scalar, tame and scaling actions constrain every
coefficient of a lift of that relation, and multiplication by \(p\) excludes a unique least term. This forces the
first two canonical subgroups to agree and puts both deformation parameters in the outer Newton range. Following the
resulting cyclic subgroups through the comparison leaves three cases, according to where their first entries
diverge. In each, Honda's first addition cocycle, invariant derivations on finite free Hopf subalgebras and torsion
points in two opposite coordinate directions push the least active weight down step by step, below the smallest
positive power allowed, unless the characters agree. \emph{Lower bound.} An Eisenstein specialization of the
universal formal deformation gives a point of prescribed order over a field of prescribed index; a compatible
Kummer extension realizes the same torsion in a group filtered by height-one pieces, and tame descent makes the two
special characters unequal without changing the index. For~(2), inertia acts on \(\mu_p\) through a character of
order \((p-1)/\gcd(e,p-1)>1\), and Grothendieck's example with \(\mu_{p^\infty}\), made explicit, lives over the given
field.
\end{proof}

For elliptic curves the question meets Raynaud's criterion of semistable reduction. Over the completion of the
maximal unramified extension of \(K\), the \emph{semistability defect} of an elliptic curve with potentially good
reduction is the order of its finite inertia image; for \(p\geq5\) a nontrivial defect lies in \(\{2,3,4,6\}\).

\begin{theorem}[\IIA, Theorem~\tn{thm-p2-ell-tame-level-one} (p.~\tp{thm-p2-ell-tame-level-one})]\label{thm:fullp}
Let \(p\geq5\) and \(m\in\{2,3,4,6\}\). Some field \(K\) as above of index \(e\) carries an elliptic curve with full
rational \(p\)-torsion and additive potentially good reduction of defect~\(m\) if and only if
\[
m\mid p+1,\qquad p-1\mid e,\qquad e\geq\frac{p^2-1}{m}.
\]
The residue field may be taken to be \(\overline{\FF}_p\).
\end{theorem}

Idea of proof: over a good extension, compare the least and the largest valuation of the coordinates of a primitive
basis of the \(p\)-torsion; tame descent acts on a generator through its tangent character, so the two valuations are
congruent modulo its order, and this gives the necessary conditions. Conversely, a basis of the universal full-level
deformation gives parameters on a regular surface; a valuation of these parameters, followed by a transverse
invariant curve, gives a discrete valuation ring of the required index with algebraically closed residue field.

\begin{corollary}[\IIA, Corollary~\tn{cor-ch06-test-case} (p.~\tp{cor-ch06-test-case})]\label{cor:testcase}
Let \(p\geq5\), let \(m\in\{2,3,4,6\}\) divide \(p+1\), and let \(e\) be a multiple of \(p-1\) with
\(e\geq(p^2-1)/m\). There are a field \(K\) as above, with residue field \(\overline{\FF}_p\), index \(e\) and
\(\mu_p\subset K\), and elliptic curves \(E_1,E_2\) over \(K\) with potentially good reduction and
\(E_1[p]\simeq E_2[p]\), whose special characters differ at an inertia element of order~\(m\). So Grothendieck's
elliptic test case fails.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:fullp} gives \(K\) and a curve \(E_1\) with full rational \(p\)-torsion, additive potentially good
reduction and defect~\(m\); the Weil pairing gives \(\mu_p\subset K\), so \(E_1[p]\simeq(\Z/p)^2\). The canonical
lift \(E\) over \(W(\overline{\FF}_p)\) of an ordinary elliptic curve over \(\overline{\FF}_p\) has \(p\)-divisible
group \(\mu_{p^\infty}\times\QQ_p/\Z_p\) \cite[Thm.~1.2.1, p.~143]{KatzST}, and \(E_2=E\otimes K\) has good reduction,
with \(E_2[p]\simeq\mu_p\times\Z/p\simeq E_1[p]\); its character is the constant~\(2\). Let \(\sigma\) be an inertia
element acting on the special fibre \(E_1'\) of a good model of \(E_1\) by an automorphism \(\alpha\) of order~\(m\).
As \(\alpha-1\) is an isogeny, \(\alpha\) acts nontrivially on \(E_1'[p^n]\) for large \(n\), hence on the
Dieudonn\'e module and on the rational Dieudonn\'e module, where it is diagonalizable with root-of-unity eigenvalues
that are not both~\(1\). Their sum is therefore not~\(2\).
\end{proof}

The curve \(E_1\) is potentially supersingular: for odd \(p\), an abelian variety with potentially good ordinary
reduction and unramified \(p\)-torsion has good reduction, in every dimension (\IIA,
Theorem~\tn{thm-p2-ell-ordinary-unramified-p}, p.~\tp{thm-p2-ell-ordinary-unramified-p}). So the counterexamples lie
in the case Grothendieck singled out, reduction with Hasse invariant zero. The curves of Theorem~\ref{thm:fullp} are
exactly the elliptic curves for which the criterion of SGA~7 \cite[Exp.~IX, Prop.~4.7]{SGA7I}, semistable reduction
when the \(n\)-torsion is unramified for some \(n\geq3\) prime to~\(p\), fails for \(n=p\), as an example of Tate's
recorded there shows that it can.

\section{Weak Lefschetz on the Frobenius-stable part of crystalline cohomology}\label{sec:lefschetz}

In \emph{Torsion en cohomologie cristalline} Grothendieck estimates the number of eigenvalues of Frobenius on the
vanishing cohomology of a hyperplane section that are \(p\)-adic units \cite[scans~3--8]{GrothCote4}. He compares the
universal coefficient sequences of crystalline and de~Rham cohomology for a smooth projective variety and a
hyperplane section, and admits, for crystalline cohomology, the integral relations that weak Lefschetz gives
\(\ell\)-adically. The admitted integral statement fails in general (Section~\ref{sec:papers}); the tome proves the
statement his estimate needs on the Frobenius-stable part, for every smooth ample divisor.

Let \(k\) be a perfect field of characteristic~\(p\), \(W=W(k)\), \(X/k\) smooth projective of pure dimension
\(n\geq1\), \(Y\subset X\) a smooth ample divisor, \(C^j(-)=H^j_{\mathrm{cris}}(-/W)\) and \(T^j(-)\) its torsion. For a
\(W\)-module \(M\) of finite length with \(\sigma\)-semilinear Frobenius put \(M_{\mathrm s}=\bigcap_rF^rM\), and for a
finite \(W\)-module \(M^{\mathrm u}=\varprojlim_a(M/p^aM)_{\mathrm s}\), its Frobenius-bijective summand, after Ogus
\cite[Lemma~4.8 and Remark~4.10, pp.~314--315]{Ogus1975}; it keeps torsion, since \(W/pW\) with its Frobenius is
Frobenius-bijective. Put
\(E=\operatorname{coker}\bigl(C^{n-1}(X)\to C^{n-1}(Y)\bigr)\) and
\(E_{\OO}=\operatorname{coker}\bigl(H^{n-1}(X,\OO_X)\to H^{n-1}(Y,\OO_Y)\bigr)\).

\begin{theorem}[\IIA, Theorem~\tn{thm-p4-stable} (p.~\tp{thm-p4-stable})]\label{thm:stable}
Restriction induces isomorphisms \(C^j(X)^{\mathrm u}\to C^j(Y)^{\mathrm u}\) for \(j<n-1\) and an injection with
finite free cokernel \(E^{\mathrm u}\) for \(j=n-1\), and there is a natural exact sequence
\[
0\longrightarrow T^n(X)[p]_{\mathrm s}\longrightarrow(E/pE)_{\mathrm s}\longrightarrow(E_{\OO})_{\mathrm s}
\longrightarrow0 .
\]
Hence \(\operatorname{rank}_WE^{\mathrm u}=\dim_k(E_{\OO})_{\mathrm s}+\dim_kT^n(X)[p]_{\mathrm s}\). Restriction
identifies the stable torsion of \(C^{n-1}(X)\) and of \(C^{n-1}(Y)\), and Frobenius is nilpotent on the torsion
of~\(E\).
\end{theorem}

Over a finite field, \(\operatorname{rank}_WE^{\mathrm u}\) is the number of unit roots of the polynomial of the
vanishing cohomology (\IIA, Corollary~\tn{cor-p4-polynomial}, p.~\tp{cor-p4-polynomial}), as in Grothendieck's
estimate, and the correction \(\dim_kT^n(X)[p]_{\mathrm s}\) takes every value on threefolds in characteristic two
(Proposition~\tn{prop-p4-prescribed}, p.~\tp{prop-p4-prescribed}).

\begin{proof}
On a smooth \(Z/k\) the projection \(a\colon\Omega^\bullet_{Z/k}\to\OO_Z[0]\) and the map
\(b\colon\OO_Z[0]\to\Omega^\bullet_{Z/k}\), \(f\mapsto f^p\), are maps of complexes with \(ab=F_{\OO}\) and
\(ba=F_{\mathrm{dR}}\); so \(a\) induces isomorphisms \(H^j_{\mathrm{dR}}(Z/k)_{\mathrm s}\simeq
H^j(Z,\OO_Z)_{\mathrm s}\), compatible with restriction. With \(I=\OO_X(-Y)\), the \(r\)th Frobenius of \(I\) factors
through \(I^{p^r}=\OO_X(-p^rY)\), whose \(H^j\) is dual to \(H^{n-j}(X,\omega_X(p^rY))\) and vanishes for \(j<n\) and
large \(r\); hence \(H^j(X,I)_{\mathrm s}=0\) for \(j<n\).

Let \(K\) be the cone of \(R\Gamma_{\mathrm{cris}}(X/W)\to R\Gamma_{\mathrm{cris}}(Y/W)\). It is perfect, and
\(K\otimes^{\mathbf L}_Wk\) is the de~Rham restriction cone \cite[Tags~07MU, 07MW, 07MX, 07MY]{Stacks}, while the
coherent restriction cone is \(R\Gamma(X,I)[1]\). The two facts give \(H^j(K\otimes^{\mathbf L}_Wk)_{\mathrm s}=0\)
for \(j<n-1\). The functor \(M\mapsto M^{\mathrm u}\) is exact, is a functorial direct summand and satisfies
\(M^{\mathrm u}/p^a\simeq(M/p^a)_{\mathrm s}\), and a stable Nakayama argument gives \(H^j(K)^{\mathrm u}=0\) for
\(j<n-1\) and \(H^{n-1}(K)^{\mathrm u}\) finite free (\IIA, Lemma~\tn{lem-p4-stable-algebra},
p.~\tp{lem-p4-stable-algebra}). The restriction sequence then gives the isomorphisms and the injection, with
\(E^{\mathrm u}\subset H^{n-1}(K)^{\mathrm u}\) free. Derived reduction gives, for every smooth proper \(Z\), an exact
sequence
\[
0\longrightarrow(C^j(Z)/p)_{\mathrm s}\longrightarrow H^j(Z,\OO_Z)_{\mathrm s}\longrightarrow
C^{j+1}(Z)[p]_{\mathrm s}\longrightarrow0 .
\]
For \(j>\dim Z\) its middle term vanishes, stable Nakayama gives \(C^j(Z)^{\mathrm u}=0\), and so
\(C^j(Z)[p]_{\mathrm s}=0\); in particular \(C^n(Y)[p]_{\mathrm s}=0\). Map the sequence for \(X\) in degree \(n-1\) to
the one for \(Y\). The left map is injective because the critical stable quotient is free, the middle map because
\(H^{n-1}(X,I)_{\mathrm s}=0\), and the right target is zero; the snake lemma gives the exact sequence of the theorem,
whose middle term is \((E/pE)_{\mathrm s}\) by exactness of stable extraction. The identity
\(E^{\mathrm u}/p\simeq(E/pE)_{\mathrm s}\) and freeness give the rank, and freeness of the critical quotient gives the
assertions on torsion.
\end{proof}

On scan~11 of the same notes Grothendieck compares two dimension defects. Kept separate, they prove the algebraic
implication from equality of dimensions to bijectivity of his comparison; its geometric antecedent is open (\IIA,
Proposition~\tn{prop:ch03-stable-torsion-defect-correction}, p.~\tp{prop:ch03-stable-torsion-defect-correction}).

\section{Mod~\texorpdfstring{\(p\)}{p} monodromy of ordinary hypersurfaces}\label{sec:monodromy}

In \S8.6 of the same notes \cite[scan~12]{GrothCote4} Grothendieck considers, on the space of smooth hypersurface
sections of degree~\(d\), the local system of the Frobenius-stable part of the coherent vanishing cohomology, a
representation of the fundamental group on an \(\FF_p\)-vector space~\(V\). He asks whether for \(n\geq2\) it is
irreducible, or even has image all of \(\operatorname{Aut}(V)\). Then, as soon as \(\dim V\geq2\), every element of
\(\FF_p\) would be a trace, and the trace formula with Chebotarev's theorem would give, over a finite field,
hypersurfaces in any nonempty open set of parameters with any prescribed number of points modulo~\(p\). He adds that,
despite Katz's help, no result of this kind seems known, even for plane curves of high degree.

Let \(n\geq2\) and let \(S_d\) be the projective space of degree-\(d\) equations in \(n+1\) variables over a field of
characteristic~\(p\). A smooth hypersurface \(Y\) is \emph{Hasse--Witt ordinary} when the linearized Frobenius of
\(H^{n-1}(Y,\OO_Y)\) is bijective. On the smooth ordinary open, the Frobenius-fixed vectors form a finite \'etale
\(\FF_p\)-local system \(V\) of rank \(h=\binom{d-1}{n}\).

\begin{theorem}[\IIA, Theorems~\tn{thm-p1-threshold}, \tn{thm-p1-images}, \tn{thm-p1-plane-images}
and~\tn{thm-p1-higher-images} (pp.~\tp{thm-p1-threshold}--\tp{thm-p1-higher-images})]\label{thm:mono}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item The geometric and arithmetic monodromy images on \(V\) coincide. They are trivial for \(d\leq n\), equal to
\(\GL_1(\FF_p)\) for \(d=n+1\), and equal to \(\GL_h(\FF_p)\) for \(d\geq n+2\), except when \(p=2\) and
\(d\equiv n+1\pmod 2\): then a canonical nowhere-zero covector \(\lambda\colon V\to\FF_2\) is invariant, and the
images are its full stabilizer \(\FF_2^{\,h-1}\rtimes\GL_{h-1}(\FF_2)\).
\item Let \(d\geq n+2\). For every finite field \(k\) of characteristic~\(p\), every nonempty open \(U\subset S_d\)
defined over \(k\) and every \(a\in\FF_p\), there are a finite extension \(k'/k\) and a smooth \(Y\in U(k')\) with
\(\#Y(k')\equiv a\pmod p\). This is sharp: for \(d\leq n\) every hypersurface has \(\#Y(k')\equiv1\), and for \(d=n+1\)
the residue \(1\) does not occur on the smooth ordinary open.
\end{enumerate}
\end{theorem}

So Grothendieck's expectation holds, except in characteristic two for one parity of the degree, where the kernel of
\(\lambda\) is an invariant hyperplane as soon as \(d\geq n+3\). For plane curves every residue occurs from degree four
on.

\begin{proof}[Steps of the proof]
\emph{The congruence.} For a smooth hypersurface over a finite field \(k'\), Katz's congruence formula
\cite[Exp.~XXII, Prop.~2.0 and Cor.~2.1, pp.~406--407]{KatzCongruence} and the vanishing of \(H^i(Y,\OO_Y)\) for
\(0<i<n-1\) give \(\#Y(k')\equiv1+(-1)^{n-1}\operatorname{Tr}(\mathrm{Frob}_{k'}\mid V_Y)\pmod p\) on the ordinary open,
where the stable part of \(H^{n-1}(Y,\OO_Y)\) is spanned by the fixed vectors. For \(d\leq n\), \(H^{n-1}(Y,\OO_Y)=0\);
for \(d=n+1\), \(V\) has rank one and Frobenius acts by an element of \(\FF_p^\times\). This is the sharpness.
\emph{Every trace for \(d\geq n+2\).} Write \(d=m+3\) and degenerate to a cubic together with \(m\) hyperplanes in
general position. The top coherent cohomology of the degenerate fibre has a filtration whose pieces are constant
spaces, rank-two quotients of the permutation modules of the three points where the cubic meets a line of the
arrangement, and the ordinary elliptic lines of the plane cubic sections; it has the generic rank. A degeneration with
a double root gives a transposition supported on one triple of points, and an isolated simple zero of the Hasse
invariant gives a scalar supported on one elliptic line (\IIA, Theorem~\tn{thm-p1-joint}, p.~\tp{thm-p1-joint}); their
traces exhaust~\(\FF_p\). The finite Lang system extends over a normal open containing this boundary, so the traces
pass to the smooth family, and Chebotarev's theorem, after a finite-cover twist and with Lang--Weil, gives points with
prescribed trace in every open. \emph{The full images.} Degenerate instead to a general arrangement of hyperplanes and
merge two of them into a quadric: the whole coherent cohomology of this family is computed by constants and finite sets
of points, and an isolated collision of two double points swaps one pair of top coordinates. An explicit elimination of
cochains turns this into a reflection, and then into transvections with known centres and covectors. An exact
commutator moves a centre along the edges of an induced Johnson graph of simplex covectors, which is connected already
for \(d=n+2\). In odd characteristic the three edge directions of a triangle have determinant \(2\) and yield every
elementary matrix; in characteristic two they span an even-sum hyperplane, whose image is the whole space in one parity
and the kernel of \(\lambda\) in the other. The cubic boundary supplies the remaining determinants in odd characteristic.
\end{proof}

The same methods give the distributions of the residues of point counts and of the rational \(p\)-torsion of plane
Jacobians over large finite fields (\IIA, Theorems~\tn{thm-p1-distribution} and~\tn{thm-p1-rational-torsion},
pp.~\tp{thm-p1-distribution}--\tp{thm-p1-rational-torsion}), and every residue in every open set for ample sections
of an arbitrary smooth projective variety beyond an explicit degree (Theorem~\tn{thm-p1-ample-residues},
p.~\tp{thm-p1-ample-residues}).

\section{Grothendieck's integral Schwarzian}\label{sec:schwarzian}

On scans~72--74 of cote~93 \cite{GrothCote93} Grothendieck characterizes the Schwarzian derivative on a smooth complex
curve as a cocycle on \'etale coordinates with values in quadratic differentials, invariant under fractional linear
transformations, and constructs from it the torsor of projective connections. Over an arbitrary base he replaces
derivatives by divided derivatives and the operator by one twelfth of it, which has integral coefficients. Let
\(X\to S\) be smooth of relative dimension one. For an \'etale coordinate \(t\) on an open \(U\subset X\) let
\(D^{(k)}_t\) be the divided derivatives, the coefficients of the Taylor expansion along the diagonal, and for an
\'etale coordinate \(f\) on \(U\) put
\[
c_t(f)=\Bigl(\frac{D^{(2)}_tf}{D^{(1)}_tf}\Bigr)^2-\frac{D^{(3)}_tf}{D^{(1)}_tf},\qquad
G_0(f,g)=\bigl(c_t(g)-c_t(f)\bigr)\,dt^2 .
\]
Over \(\QQ\), \(c_t(f)=-\tfrac16\{f,t\}\), with \(\{f,t\}\) the classical Schwarzian derivative.

\begin{proposition}[\IIA, Proposition~\tn{prop-ch11-integral-schwarzian} (p.~\tp{prop-ch11-integral-schwarzian})]
\label{prop:schwarz}
For \'etale coordinates \(t,s,f\) on \(U\), \(c_t(f)\,dt^2=c_t(s)\,dt^2+c_s(f)\,ds^2\); so \(G_0\) does not depend
on~\(t\), and \(G_0(f,g)+G_0(g,h)=G_0(f,h)\). Moreover \(c_t(af+b)=c_t(f)\) for a unit \(a\) and a function \(b\) on the
base, and \(c_t(1/f)=c_t(f)\) for a unit~\(f\); hence \(G_0(f,\gamma\circ g)=G_0(f,g)\) for every fractional linear
transformation~\(\gamma\).
\end{proposition}

\begin{proof}
All identities are identities between Taylor coefficients at a point, so it suffices to work with power series over a
ring. Write \(s=s_0+ah+bh^2+ch^3+\cdots\) with \(h=t-t(x)\) and \(a\) a unit, and \(f=r_0+Ak+Bk^2+Ck^3+\cdots\) with
\(k=s-s_0\) and \(A\) a unit. The first Taylor coefficients of \(f\) in \(h\) are \(r_1=Aa\), \(r_2=Ab+Ba^2\),
\(r_3=Ac+2Bab+Ca^3\), and
\[
r_2^2-r_1r_3=A^2(b^2-ac)+a^4(B^2-AC);
\]
dividing by \(r_1^2=A^2a^2\) gives \(c_t(f)=c_t(s)+a^2c_s(f)\), and \(ds^2=a^2dt^2\) at the point. Only \(a\) and \(A\)
were inverted. For the inverse, if \(f=f_0+f_1h+f_2h^2+f_3h^3+\cdots\) with \(f_0,f_1\) units, the coefficients
\(h_1,h_2,h_3\) of \(1/f\) are \(-f_1/f_0^2\), \(f_1^2/f_0^3-f_2/f_0^2\) and \(-f_3/f_0^2+2f_1f_2/f_0^3-f_1^3/f_0^4\),
so that \(h_2^2-h_1h_3=(f_2^2-f_1f_3)/f_0^4\) and \(h_1^2=f_1^2/f_0^4\). Affine maps and \(g\mapsto1/g\) generate the
fractional linear transformations locally.
\end{proof}

So the torsor of projective connections exists over every base. Grothendieck expected, in characteristic zero, that
the vanishing of the Schwarzian difference forces \(g\) to be a fractional linear transformation of~\(f\) (the same
computation as below proves this \'etale locally on the base), observed that this fails in characteristic~\(p\), and
hoped on scan~122 that it holds modulo transformations whose coefficients are killed by the first three divided derivatives.
In characteristic \(p\) those functions are, on \(A[t]\), the polynomials in \(t^q\) with \(q=p\) for \(p\geq5\),
\(q=4\) for \(p=2\) and \(q=9\) for \(p=3\), and \(G_0(t,t+t^q)=0\) although \(t\) and \(t+t^q\) agree to order two
(\IIA, Proposition~\tn{prop-ch11-rigidity-fails}, p.~\tp{prop-ch11-rigidity-fails}). For \(p\geq5\) his hope holds.

\begin{proposition}[\IIA, Proposition~\tn{prop-ch11-rigidity-p5} (p.~\tp{prop-ch11-rigidity-p5})]\label{prop:rigid}
Let \(S\) have characteristic \(p\geq5\), and let \(f,g\) be \'etale coordinates on \(U\). Then \(G_0(f,g)=0\) if and
only if, \'etale locally on \(U\), \(g=\gamma\circ f\) with \(\gamma\in\mathrm{SL}_2(\OO'_U)\), where
\(\OO'_U=\ker(d\colon\OO_U\to\Omega^1_{U/S})\).
\end{proposition}

\begin{proof}
Sufficiency follows from the computation above, which uses Taylor coefficients up to order three only. Put \(t=f\) and
\(D=D^{(1)}_t\); as \(p\geq5\), \(D^{(2)}_t=\tfrac12D^2\) and \(D^{(3)}_t=\tfrac16D^3\), and the common kernel of the
three is \(\ker D=\OO'_U\). Choose \'etale locally \(y\) with \(y^2=(Dg)^{-1}\). A direct computation gives
\(c_t(g)=D^2y/(3y)\), so \(G_0(t,g)=0\) means \(D^2y=0\). Then \(b=Dy\) and \(a=y-bt\) lie in \(\OO'_U\), and
\(y=a+bt\). Since \(y\) is a unit and \(\OO_U\) is locally free of rank \(p\) over \(\OO'_U\), \(a\) and \(b\) generate
the unit ideal of \(\OO'_U\); choose \(\alpha,\beta\in\OO'_U\) with \(\alpha a-\beta b=1\). Then
\(D\bigl((\alpha t+\beta)/(a+bt)\bigr)=(a+bt)^{-2}=Dg\), so \(g=(\alpha t+\beta)/(a+bt)+e\) with \(e\in\OO'_U\), which is
\(\gamma\circ t\) for \(\gamma=\begin{psmallmatrix}\alpha+eb&\beta+ea\\ b&a\end{psmallmatrix}\), of determinant~\(1\).
\end{proof}

On scans~135--136 Grothendieck proposes that the uniformizing projective connection of a punctured curve have at most
simple poles at the punctures. It has residue \(\tfrac12\) at a cusp, the residue of \(\log t\); with the residues
prescribed, the counts of projective connections on a pointed curve hold in every genus (\IIA,
Proposition~\tn{prop-ch11-regular-count}, p.~\tp{prop-ch11-regular-count}).

On scans~193--198 of the same cote Grothendieck asks whether a connection whose \(p\)-curvatures vanish for almost
all~\(p\) has finite monodromy, and splits the rank-one case into questions. For a line bundle with such a connection
over a number field, its class is torsion, an integral multiple of a closed form whose reductions are locally
logarithmic is logarithmic, and on an abelian scheme the corresponding point of the universal vector extension has
finite order (\IIA, Theorem~\tn{thm-ch11-rank-one}, p.~\tp{thm-ch11-rank-one}); these follow from Bost's
theorem \cite[Thm.~2.9, p.~178]{Bost2001}. His question~(e), which keeps only the underlying point of the abelian
scheme, has a negative answer.

\begin{proposition}[\IIA, Proposition~\tn{prop-ch11-question-e} (p.~\tp{prop-ch11-question-e})]\label{prop:qe}
Let \(A\) be the elliptic curve \(y^2=x^3-25x\) over \(\Spec\Z[1/10]\) and \(\omega\) the section extending
\(P=(-4,6)\). For every closed point \(s\), of characteristic \(p\), the point \(\omega(s)\) lifts under the
Verschiebung \(V\colon A_s^{(p)}\to A_s\) to a \(k(s)\)-point, but \(\omega\) has infinite order.
\end{proposition}

\begin{proof}
If \(A(\FF_p)\) has no point of order~\(p\), then \(V\colon A^{(p)}(\FF_p)\to A(\FF_p)\) is bijective: the two groups
have the same order, and the \(\FF_p\)-points of \(\ker V\) form a \(p\)-subgroup of \(A^{(p)}(\FF_p)\), which has
none. For \(p\neq2,5\) the curve has good reduction and \(A(\FF_p)\supset(\Z/2)^2\), so \(4\) divides
\(N_p=|A(\FF_p)|\); for \(p\geq7\), \(p\mid N_p\) together with the Hasse bound \(N_p<2p\) would force \(N_p=p\), which is
odd, and \(N_3=4\). So every \(\omega(s)\) lifts. The point \(2P=\bigl(\tfrac{1681}{144},-\tfrac{62279}{1728}\bigr)\) is
not integral, so \(P\) has infinite order by the Nagell--Lutz theorem \cite[Ch.~VIII, Cor.~7.2]{Silverman2009}.
\end{proof}

\section{Integration over simplices and the shadows of integral cohomology}\label{sec:shadows}

In a lecture of December 1975 at the IH\'ES, of which Cartan published an account \cite[\S7]{Cartan1976}, and in the
notes of cotes~136 and~137 \cite{GrothCote136,GrothCote137}, Grothendieck replaced Sullivan's rational polynomial forms
on simplices by an integral construction: the constant \(1\) of the simplex becomes a variable \(T\) with divided
powers. Let \(k\) be a commutative ring and \(k\{T\}\) the divided-power polynomial algebra. On the \(q\)-simplex let
\(\Phi_{[q]}\) be the free module on \(X_0,\dots,X_q\), \(T=X_0+\dots+X_q\), and \(\Psi=\Phi/kT\); the bigraded
simplicial algebra \(C^{p,q}_*=\Gamma^p\Phi\otimes\bigwedge^q\Psi\), with \(d(X_i^{[m]})=X_i^{[m-1]}\,dX_i\), is a
\(k\{T\}\)-algebra. For a simplicial set \(\mathcal X\), \(H^{n-q,q}_{\mathrm{DRpd}}(\mathcal X,k)\simeq
H^q(\mathcal X;k)\otimes kT^{[n]}\) for \(0\leq q\leq n\), with \(T^{[j]}\) acting by \(\binom{n+j}{j}\): in exterior
degree \(q\) the cohomology is the \emph{shadow} \(H^q(\mathcal X;k)\otimes k\{T\}^{\geq q}\) of integral cohomology
(\IIA, Theorem~\tn{thm-ch15-shadows}, p.~\tp{thm-ch15-shadows}). Grothendieck proves this on the simplices; the
passage to every simplicial set is Lemma~\tn{lem-ch15-topos} of the tome. Integration over the simplices makes the
isomorphism explicit.

\begin{theorem}[\IIA, Theorem~\tn{thm-ch16-integration} (p.~\tp{thm-ch16-integration})]\label{thm:integration}
Let \(n\geq0\), and let \(A^q=\Gamma^{n-q}\Phi\otimes\bigwedge^q\Psi\), \(0\leq q\leq n\), be the row of total degree
\(n\).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item There is a unique morphism of complexes of simplicial modules \(u\) from \(A^\bullet\) to the normalized cochains
\(\bigwedge^{\bullet+1}\Phi\) of the standard simplices that sends \(T^{[n]}\) to \(T\). In the coordinates of the
\(q\)-simplex, over every ring,
\[
\int_{\Delta^q}X_1^{[a_1]}\cdots X_q^{[a_q]}\,dX_1\wedge\cdots\wedge dX_q=T^{[a_1+\dots+a_q+q]} .
\]
\item On every simplicial set \(u\) induces the isomorphism of the shadow theorem, with \(T^{[n]}\mapsto1\).
\item For classes \(x,y\) of total degrees \(n,m\), \(u(xy)=\binom{n+m}{n}\,u(x)\smile u(y)\); on cochains \(u\) is not
multiplicative.
\end{enumerate}
\end{theorem}

\begin{proof}
A morphism to the cochains of the simplices is the same as a Stokes family, maps \(k_q\colon A^q_{[q]}\to k\) with
\(k_q(\partial\omega)=k_{q+1}(d\omega)\) for the alternating sum \(\partial\) of the faces; since each row resolves
\(kT^{[n]}\) on every simplex and vanishes above the simplex's dimension, such a family is determined by \(k_0\), which
extends uniquely (\IIA, Proposition~\tn{prop-ch16-stokes}, p.~\tp{prop-ch16-stokes}; scans~54--56 and~65--69 of
cote~136). Over \(\QQ\), where \(X^{[a]}=X^a/a!\), one Stokes family is integration over the simplex
\(\{X_i\geq0,\ \sum_{i\geq1}X_i\leq T\}\) with \(X_0=T-\sum_{i\geq1}X_i\); induction on \(q\), integrating first in
\(X_q\) with the Beta integral \(\int_0^U(U-x)^{[c]}x^{[a]}\,dx=U^{[c+a+1]}\), gives
\(\int_{\Delta^q}X_0^{[c]}X_1^{[a_1]}\cdots X_q^{[a_q]}\,dX_1\cdots dX_q=T^{[c+|a|+q]}\). The forms over \(\Z\) lie in those
over \(\QQ\), and uniqueness shows that the integral family is the restriction of this one; base change gives every
\(k\). Statement~(2) follows by dimension shifting along the two resolutions of \(kT^{[n]}\), the row and the cochains.
For~(3), \(u\circ(\text{product})\) and \(\smile\circ(u\otimes u)\) are morphisms out of the tensor product of two rows,
which resolves \(kT^{[n]}\otimes kT^{[m]}\) on each simplex; on the augmentation they differ by the factor in
\(T^{[n]}T^{[m]}=\binom{n+m}{n}T^{[n+m]}\), so they agree in cohomology up to that factor. On \(\Delta[2]\),
\(u(dX_1\wedge dX_2)\) is the fundamental cochain, while \(\binom21\,u(dX_1)\smile u(dX_2)\) is twice it.
\end{proof}

The theorem proves Grothendieck's statement on cote~137, scan~4, with the uniqueness he adds on scan~73, and gives the
product formula for the shadows a proof independent of Cartan's axioms (\IIA, Proposition~\tn{prop-ch15-products},
p.~\tp{prop-ch15-products}). The Dirichlet and Beta integrals are classical; their divided-power form is what makes
them integral.

On cote~136 Grothendieck also states twice, without proof, a vanishing on which the full faithfulness of the shadows
rests: with \(S=k\{T\}\),
\[
\Ext^n\bigl((\tau_{N-i}S)[-i],M\otimes_kS\bigr)=0\qquad(n>0).
\]
His own deduction needs the case of injective modules~\(M\). The tome proves it over every commutative ring, in the
following form.

\begin{theorem}[\IIA, Theorem~\tn{thm-ch17-derived} (p.~\tp{thm-ch17-derived})]\label{thm:derived}
Let \(k\) be a commutative ring, \(S=k\{T\}\), \(K\) a complex of \(k\)-modules and \(k[-j]=S/S^+\) placed in degree
\(j\geq0\). Then \(\mathbf R\Hom_S\bigl(k[-j],K\otimes_kS\bigr)=0\). Hence the shadow functors are fully faithful on
derived categories, and the integral cochains of a simplicial set are recovered, up to quasi-isomorphism, from its
divided-power de~Rham complex with its \(k\{T\}\)-module structure (\IIA, Theorem~\tn{thm-ch17-cochains},
p.~\tp{thm-ch17-cochains}).
\end{theorem}

\begin{proof}[Steps of the proof]
A free resolution of \(\Z\) over \(\Z\{T\}\) remains a resolution after \(\otimes k\), which reduces the theorem to
\(k=\Z\) and to \(G=\mathbf R\Hom_{\Z\{T\}}(\Z[-j],A\otimes\Z\{T\})\) for a complex of abelian groups~\(A\). Modulo~\(p\):
by Lucas's congruence \(\FF_p\{T\}=\bigotimes_{r\geq0}\FF_p[T_r]/(T_r^p)\) with \(T_r=T^{[p^r]}\); the subalgebra
\(S_{(R)}\) generated by \(T_0,\dots,T_{R-1}\) is a finite graded Frobenius algebra, hence self-injective, with socle in
degree \(p^R-1\), and \(\FF_p\{T\}\) is free over it. So the derived maps from \(\FF_p\{T\}\otimes_{S_{(R)}}\FF_p\),
placed in degree \(j\), vanish once \(p^R-1>j\), and a Milnor sequence passes to the colimit \(\FF_p\). Hence
\(G\otimes^{\mathbf L}\Z/p=0\) for every prime~\(p\). Rationally \(\QQ\{T\}=\QQ[T]\), and
\(\mathbf R\Hom(\QQ[-j],Y)\) is the fibre of multiplication by \(T\) from degree \(j\) to degree \(j+1\), which is an
isomorphism on \(Y=A_{\QQ}\otimes\QQ[T]\) in degrees \(j\geq0\). An arithmetic fracture square assembles the two.
\end{proof}

\section{Results first posted as papers of ours}\label{sec:papers}

\paragraph{Crystals and stratifications.} Let \(S\) be locally Noetherian and \(X\to S\) flat and locally of finite
presentation. On the ordinary infinitesimal site, restriction to \(X\) is an equivalence between quasi-coherent
crystals whose value on \(X\) is coherent and coherent stratified \(\OO_X\)-modules, and between crystals whose value
on \(X\) is flat and flat stratified \(\OO_X\)-modules, with no bound on the rank (\IIA,
Theorem~\tn{thm:ordinary-coefficient-comparison}, p.~\tp{thm:ordinary-coefficient-comparison}). Grothendieck proposed
extending this comparison from smooth morphisms to flat morphisms of finite presentation, keeping a Noetherian base and
coherent coefficients \cite[scans~6--7]{GrothCote6}; the first part of the theorem proves that assertion. The hypotheses
are needed: over a non-Noetherian square-zero base the rank-one structure crystal has a nonidentity automorphism that is
invisible on \(X\), and over a regular Noetherian base a nonzero morphism with a noncoherent, nonflat target vanishes on
\(X\) (Examples~\tn{ex:ordinary-ghost-nonnoetherian} and~\tn{ex:ordinary-ghost-coherent-boundary},
p.~\tp{ex:ordinary-ghost-nonnoetherian}). Idea of proof: each test is compared with the completed graph of \(X\) in
it, and effectivity is proved separately for coherent and for flat coefficients. In characteristic~\(p\), relative
Frobenius division describes the crystals with arbitrary quasi-coherent coefficients over any base
(Theorem~\tn{thm:ordinary-frobenius-division}, p.~\tp{thm:ordinary-frobenius-division}). First posted as
\hex{2612.00027}.

\paragraph{Dieudonn\'e crystals over a reduced base.} For every prime \(p\), let
\(R=\FF_p[a,b,c,d]/\allowbreak(ac,ad,bc,bd)\), two affine planes meeting at a point. Over \(\Spec R\) there is a nonzero morphism of
crystalline Dieudonn\'e crystals \(\eta\colon\mathbb D(\mu_{p^\infty})\to\mathbb D(\QQ_p/\Z_p)\) with \(p\eta=0\),
although \(\Hom(\QQ_p/\Z_p,\mu_{p^\infty})=0\); the same holds over \(R[t_1,t_2,\dots]\) (\IIA,
Theorem~\tn{thm:ch04-reduced-dieudonne}, p.~\tp{thm:ch04-reduced-dieudonne}). So the crystalline Dieudonn\'e functor
is not full over a reduced base of finite type. Grothendieck considers in his manuscripts whether this functor could be
fully faithful \cite[scan~114, item~II]{GrothCote129}; the counterexample of Berthelot and Ogus has the nonreduced base
\(\Spec k[x,y]/(x^2,xy,y^2)\) \cite[Appendix, pp.~197--198]{BerthelotOgus1983}. Idea of proof: \(\eta\) is an explicit
horizontal crystalline scalar, defined on every divided-power test and killed by \(p\) and by Frobenius
(Proposition~\tn{prop:ch04-reduced-all-test-scalar}, p.~\tp{prop:ch04-reduced-all-test-scalar}); a finite
divided-power algebra shows that it is nonzero, also at \(p=2\). First posted as \hex{2611.01501}.

\paragraph{The two Lubin--Tate lattices.} Let \(A\) be the ring of integers of a finite extension of \(\QQ_p\), with
ramification index \(e\), and compare the tangent lattice and the full de Rham Dieudonn\'e lattice of a Lubin--Tate
group over \(A\) with their special-fibre counterparts, through the crystalline comparison normalized to be the
identity at the special point. The tangent lattices agree; the full lattices agree exactly when \(e\leq p\); every
elementary divisor of the comparison is determined, the nonzero ones come in opposite pairs, and the largest is
\(\max(0,e-p)\) (\IIA, Theorems~\tn{ch05-lt-comparison} and~\tn{ch05-lt-smith},
pp.~\tp{ch05-lt-comparison}--\tp{ch05-lt-smith}). This answers the question of Grothendieck's crystalline notes
\cite[scans~44, 46, 48 and~50]{GrothCote8}, at every prime including two. The endpoint differs from those for the
divided powers of the maximal ideal, \(e\leq p-1\), and for their nilpotence, \(e<p-1\) (Proposition~\tn{ch05-lt-pd},
p.~\tp{ch05-lt-pd}). Idea of proof: an explicit Breuil window and Lau's crystalline realization, with its modification
at \(p=2\) \cite[Rem.~6.3, Cor.~6.7, Prop.~7.1, pp.~2245--2249]{Lau2014}, identify Frobenius and the Hodge quotient;
the normalized comparison is then the unique solution of a Frobenius equation, a convergent product, whose elementary
divisors are computed factor by factor. First posted as \hex{2612.00023}.

\paragraph{Integral weak Lefschetz.} Grothendieck admitted, for crystalline cohomology, that restriction from a
smooth projective variety of dimension~\(n\) to a smooth hyperplane section is injective in degree \(n-1\) with
torsion-free cokernel, first for sections of sufficiently high degree, a qualification he then struck out
\cite[scans~3--4]{GrothCote4}. For every prime \(p\) there are a smooth projective threefold \(Z\) and a very ample
line bundle \(B\) such that restriction \(H^2_{\mathrm{cris}}(Z/W)\to H^2_{\mathrm{cris}}(Y/W)\) to every smooth
\(Y\in|B^d|\) is injective, with torsion-free cokernel exactly when \(d\geq2\); in characteristic two another threefold
has restriction kernels \((W/2W)^{2602}\) and \(W/2W\) on every smooth section of degree one and two (\IIA,
Theorems~\tn{thm-wl-B} and~\tn{thm-wl-C}, p.~\tp{thm-wl-B}). With his qualification the relations hold: for \(d\) at
least the regularity of all the \(\Omega^a\) of the ambient variety (Theorem~\tn{thm-wl-regularity},
p.~\tp{thm-wl-regularity}). Idea of proof: a surface with a very ample \(A\) and \(H^1(X,A^{-1})\neq0\), after Raynaud
and Tango, has a nonzero kernel of \(H^1(X,\OO_X)\to H^1(Y,\OO_Y)\) for smooth \(Y\in|A|\) and none in higher degree;
on a product with \(\mathbf P^1\) the universal coefficient sequence turns this coherent kernel into \(p\)-torsion of
the section that does not come from the threefold. First posted as \hex{2612.00022}.

\paragraph{Theta curves in characteristic two.} On an ordinary principally polarized abelian surface over a
perfect field of characteristic two, the monodromy of the smooth ordinary curves in \(|3d\Theta|\), on their \'etale
\(\FF_2\)-cohomology modulo that of the surface, is the full general linear group for odd~\(d\); for even \(d\) it
is the full pointwise stabilizer of a three-dimensional space of invariant covectors, which come from the kernel of the
dual Verschiebung (\IIA, Theorem~\tn{thm-p3a-theta-geometric-conclusions},
p.~\tp{thm-p3a-theta-geometric-conclusions}). This is Grothendieck's monodromy question of Section~\ref{sec:monodromy}
for curves on an abelian surface, where it has a canonical obstruction. Idea of proof: the cubic Hasse divisor is
geometrically integral and its generic inertia acts by transvections; McLaughlin's classification of irreducible
linear groups over \(\FF_2\) generated by transvections, with a computation that excludes an invariant alternating
form, gives the full linear group on the irreducible part, and the vanishing of \(H^1(\GL_n(\FF_2),\FF_2^n)\) for
\(n\geq4\) recovers the translations; degree \(d\) is reached by attaching \(d-1\) fixed ordinary cubics to a moving
one. First posted as \hex{2611.01461}, whose first version described the invariant covectors as three covectors; the tome
proves the complete invariant-operator calculation and its arithmetic descent.

\paragraph{The weak-formal site.} For the flat weak-formal site of Grothendieck's notes of cote~7, first cohomology
with rational structural coefficients is rigid cohomology on every smooth separated scheme of finite type over a
perfect field (\IIA, Theorem~\tn{thm-wf-nolift}, p.~\tp{thm-wf-nolift}), while integral first cohomology vanishes on the
affine line and the multiplicative group (Theorem~\tn{thm-wf-affine}, p.~\tp{thm-wf-affine}); so both of his tests fail
integrally. First posted as \hex{2612.00012}. The tome adds that the integral module is finite free and equal, on
a smooth proper scheme, to the Frobenius-stable part of crystalline cohomology (Theorem~\tn{thm-wf-proper-integral-comparison},
p.~\tp{thm-wf-proper-integral-comparison}), and that it does not change on dense opens, so that it is a birational
invariant (Theorem~\tn{thm-wf-arbitrary-dense-open}, p.~\tp{thm-wf-arbitrary-dense-open}).
\section{Other new results}\label{sec:placed}

Among the other results that Book~II.A lists as new, each in a sentence; its section \emph{New findings} (p.~v) gives
all of them with their pages.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Divided powers.} The envelope of \((p,xy,xz)\) in \(\Z_p[x,y,z]\) has independent classes of
order \(p\) at every pair of adjacent positive \(p\)-power levels, which survive \(p\)-adic completion
(\IIA, Proposition~\tn{prop:ch04-countable-pd-torsion}, p.~\tp{prop:ch04-countable-pd-torsion}).
\item \emph{Cartier.} The inverse Cartier isomorphism, Cartier's for a field with a \(p\)-basis \cite[Prop.~6,
pp.~197--199]{Cartier1958} and, in Deligne's construction, Katz's for smooth morphisms \cite[Thm.~(7.2), p.~200]{Katz1970},
holds over the image ring of Frobenius, also when relative Frobenius is not injective and the \(p\)-basis is infinite
(Theorem~\tn{thm:ch03-ct-inverse-cartier}, p.~\tp{thm:ch03-ct-inverse-cartier}). Raynaud shows that Cartier's pairing
\((f,g)\mapsto c(f\,dg)\) makes the sheaf of locally exact differentials on a curve self-dual
\cite[\S4.1, p.~118]{Raynaud1982}; in the tome this quotient pairing uses the index \(i+j=p\) and has determinant
\((-1)^{(p+1)/2}\) for odd \(p\), which corrects the formulas in Grothendieck's notes \cite[scans~183--185]{GrothCote93}
(Propositions~\tn{prop:c-trace-quotient-pairing} and~\tn{prop:c-trace-pfaffian},
pp.~\tp{prop:c-trace-quotient-pairing}--\tp{prop:c-trace-pfaffian}).
\item \emph{Generic closure.} For a supersingular elliptic curve \(E\) in characteristic two, a flat generic subgroup of
\(E[4]^2\) over the regular plane can have a schematic closure that is not flat and not a subgroup scheme, of generic
rank \(16\) and fibre length \(24\) at the origin (Corollary~\tn{cor:ch04-elliptic-nonhopf-closure},
p.~\tp{cor:ch04-elliptic-nonhopf-closure}).
\item \emph{Finite group schemes and universal extensions.} A canonical de Rham complex of a finite group scheme over an
arbitrary scheme, with its Hodge triangle and derived base change (Theorem~\tn{thm:ch05-delta-all-bases},
p.~\tp{thm:ch05-delta-all-bases}). Entire universal extensions can depend on the chosen lift, and a lifted Lie line
need not integrate to a vector subgroup (Propositions~\tn{prop:ch05-ue-entire-group-dependence}
and~\tn{prop:ch05-ue-nonintegrable-lie-line}, pp.~\tp{prop:ch05-ue-entire-group-dependence}--\tp{prop:ch05-ue-nonintegrable-lie-line}).
\item \emph{Formal groups.} Invariant derivatives on the cyclic displays of height \(h\) and type a nonempty proper subset
\(A\subset\Z/h\Z\) satisfy sharp directional divisibility bounds with affine loss \(h-|A|\) (Theorem~\tn{thm:ch05-cyclic-divisibility}, p.~\tp{thm:ch05-cyclic-divisibility}), with
antecedents in Katz \cite[Main Thm.~3.11, pp.~672--673]{Katz1981} and in Bannai and Kobayashi \cite[Props.~3.3--3.5,
pp.~529--532]{BannaiKobayashi2016}. In dimension one the slope is \(1/(p-1)-1/(p^h-1)\) and the loss \(h-1\), the bound
proved in \hex{2611.00938} for every one-dimensional formal group whose multiplication by \(p\) is divisible by \(p\)
below degree \(p^h\). Grothendieck's letter to Tate twists the formal group of a supersingular elliptic curve over a finite field by a unit of
transcendental determinant, which gives a formal group that is a formal subgroup of no abelian variety's formal group,
even after a finite extension \cite[his pp.~60--61, scans~50--51]{GrothCote6}; the tome realizes this by an explicit
height-two Dieudonn\'e module over \(\FF_p\) and excludes every nonzero homomorphism to an abelian formal completion
after any finite extension (Theorem~\tn{thm:finite-field-formal-nonembedding},
p.~\tp{thm:finite-field-formal-nonembedding}).
\item \emph{Frobenius ranks of curves on abelian surfaces.} In characteristic two the generic stable rank of the curves
in a fixed linear system on a fixed abelian surface is computed for cubed systems of odd Euler characteristic, for
positive-index polarizations on surfaces of two-rank one, for rectangular systems on products and for primitive
polarizations of odd prime type (\IIA, Theorem~\tn{thm-p3b-synthesis}, p.~\tp{thm-p3b-synthesis}); Chapter~10 treats
theta curves on nonordinary surfaces (p.~\tp{ch:nonordinary-theta}).
\item \emph{Witt groups and power operations.} On the classifying topos of \(O(n)\) over \(\FF_2\), for even \(n\geq2\),
the sum of the universal quadratic module and its opposite is not hyperbolic, while it is on every locally ringed topos
where \(2\) is invertible (Proposition~\tn{prop-ch14-BO2}, p.~\tp{prop-ch14-BO2}). The identity
\(2\lambda^2(E)+E=E^2\), boxed in Grothendieck's notes on power operations, holds neither for finite \(G\)-sets nor for
representations of \(\mathfrak S_2\) (Proposition~\tn{prop-ch14-tensor-expansion}, p.~\tp{prop-ch14-tensor-expansion}).
\item \emph{Simplicial modules.} Grothendieck's formula recovering Sullivan's complex as the quotient by \(T-1\) holds on
finite simplicial sets and fails on an infinite disjoint union of points (Proposition~\tn{prop-ch15-sullivan},
p.~\tp{prop-ch15-sullivan}). Exterior, symmetric and divided powers do not preserve the simplicial modules with
projective homotopy over \(\Z\), as his marginal note says (Proposition~\tn{prop-ch16-powers}, p.~\tp{prop-ch16-powers}).
The ideal of \(\Z_p\) generated by the \(p^j/j!\), \(j\geq i\), about which he asked, is computed
(Proposition~\tn{prop-ch17-zp}, p.~\tp{prop-ch17-zp}).
\item \emph{Endomorphisms and coalgebras.} The endomorphisms of Grothendieck's simplicial algebra of divided-power forms
are classified (Theorem~\tn{thm-ch18-endo}, p.~\tp{thm-ch18-endo}); the automorphism group of the completed algebra is a
semidirect product \(N\rtimes\Omega^0\), with \(\Omega^0\) an affine group scheme over \(\Z\) and \(N\) the group of null
sequences in the \(2\)-torsion, which no affine scheme represents (Theorem~\tn{thm-ch18-omega}, p.~\tp{thm-ch18-omega}).
For a flat cocommutative coalgebra and a divided-power ideal, the convolution ideal has a functorial divided-power
structure, which answers the three questions of scan~324 of cote~136 (Theorem~\tn{thm-ch18-convolution},
p.~\tp{thm-ch18-convolution}).
\item \emph{\(F\)-isocrystals.} Over an algebraically closed field,
\(E_\lambda\otimes E_{\lambda'}\simeq E_{\lambda+\lambda'}^{\,d(\lambda)d(\lambda')/d(\lambda+\lambda')}\), with \(d\) the
denominator of the slope, which answers Grothendieck's exercise on his sheets on \(F\)-isocrystals
(Proposition~\tn{prop-appA-tensor}, p.~\tp{prop-appA-tensor}).
\end{itemize}
\appendix
\section{The exact computation for Section~\ref{sec:colie}}\label{sec:code}

Write a lift of a matrix \(T\) of order \(o\) over \(\FF_p\) as \(T+pX\). The conditions \((T+pX)^o=I\) and the
commutation of the lifts modulo \(p^2\) are linear equations in the entries of the matrices \(X\) over \(\FF_p\) (\IIA,
p.~\tp{prop:ch05-general-linear-sections}). The Python program below decides their consistency by Gaussian elimination. It prints
\texttt{False} for the transvection \(I+E_{12}\) at \(p=5,7,11,13\), the pair at \(p=3\) and the four involutions at
\(p=2\) in the proof of Theorem~\ref{thm:rank}, and the pair \(T_1,T_2\) in the proof of Theorem~\ref{thm:bbm};
\texttt{True} for two controls; and the orders \(6\), \(168\) and \(48\) of the three section groups, each mapping
onto \(\GL_d(\FF_p)\).
{\scriptsize
\begin{verbatim}
import itertools
def mul(A, B, m=0):
    C = [[sum(a * b for a, b in zip(r, c)) for c in zip(*B)] for r in A]
    return [[x % m for x in r] for r in C] if m else C
def eye(n): return [[int(i == j) for j in range(n)] for i in range(n)]
def pw(A, e):
    R = eye(len(A))
    for _ in range(e): R = mul(R, A)
    return R
def unit(n, pairs):                                   # I + sum of the matrix units E_ij
    M = eye(n)
    for i, j in pairs: M[i - 1][j - 1] += 1
    return M
def rank(rows, p):                                    # Gaussian elimination over F_p
    rows, k = [r[:] for r in rows], 0
    for c in range(len(rows[0])):
        i = next((i for i in range(k, len(rows)) if rows[i][c] % p), None)
        if i is None: continue
        rows[k], rows[i] = rows[i], rows[k]
        inv = pow(rows[k][c], -1, p); rows[k] = [x * inv % p for x in rows[k]]
        for i in range(len(rows)):
            if i != k and rows[i][c] % p:
                f = rows[i][c]
                rows[i] = [(x - f * y) % p for x, y in zip(rows[i], rows[k])]
        k += 1
    return k
def liftable(Ts, o, p):         # are there commuting lifts T + pX of order o modulo p^2?
    n, K = len(Ts[0]), len(Ts); N = K * n * n
    v = lambda k, i, j: k * n * n + i * n + j
    eqs, ij = [], list(itertools.product(range(n), repeat=2))
    for k, T in enumerate(Ts):                        # (T + pX)^o = I modulo p^2
        c = pw(T, o)
        for i, j in ij:
            assert (c[i][j] - (i == j)) % p == 0; row = [0] * (N + 1)
            for a in range(o):
                L, R = pw(T, a), pw(T, o - 1 - a)
                for s, t in ij: row[v(k, s, t)] += L[i][s] * R[t][j]
            row[N] = (c[i][j] - (i == j)) // p; eqs.append([x % p for x in row])
    for k, l in itertools.combinations(range(K), 2):  # the commutators vanish modulo p^2
        A, B = Ts[k], Ts[l]
        c = [[x - y for x, y in zip(r, s)] for r, s in zip(mul(A, B), mul(B, A))]
        for i, j in ij:
            assert c[i][j] % p == 0; row = [0] * (N + 1)
            for s in range(n):
                row[v(l, s, j)] += A[i][s]; row[v(l, i, s)] -= A[s][j]
                row[v(k, i, s)] += B[s][j]; row[v(k, s, j)] -= B[i][s]
            row[N] = c[i][j] // p; eqs.append([x % p for x in row])
    return rank([r[:-1] for r in eqs], p) == rank(eqs, p)
for p in (5, 7, 11, 13): print("transvection, p =", p, liftable([unit(2, [(1, 2)])], p, p))
print("p = 3, control:", liftable([unit(2, [(1, 2)])], 3, 3))
print("p = 3, pair:", liftable([unit(3, [(1, 2)]), unit(3, [(1, 3)])], 3, 3))
print("p = 2, four:", liftable([unit(4, [e]) for e in ((1, 3), (1, 4), (2, 3), (2, 4))], 2, 2))
T1, T2 = unit(4, [(1, 3), (2, 4)]), unit(4, [(1, 4), (2, 3), (2, 4)])
print("p = 2, T1, T2:", liftable([T1, T2], 2, 2))
print("p = 2, control:", liftable([unit(3, [(1, 3)]), unit(3, [(2, 3)])], 2, 2))
def orders(gens, m, p):          # orders of the group modulo m and of its image modulo p
    key = lambda M: tuple(tuple(x % m for x in r) for r in M)
    G = {key(eye(len(gens[0])))}; new = list(G)
    while new:
        new = {key(mul([list(r) for r in g], h, m)) for g in new for h in gens} - G
        G.update(new)
    return len(G), len({tuple(tuple(x % p for x in r) for r in g) for g in G})
print("(2,2):", orders([[[0, -1], [1, -1]], [[0, 1], [1, 0]]], 4, 2))
A3, B3 = [[1, 1, 0], [0, 3, 0], [0, 2, 3]], [[0, 0, 1], [1, 0, 0], [0, 1, 0]]
print("(3,2):", orders([A3, B3], 4, 2))
i_, j_ = [[0, 1], [-1, 0]], [[2, 2], [2, -2]]; k_ = mul(i_, j_)   # 5 = 1/2 and 7 = 1/4 mod 9
q = [[(-(a == b) + i_[a][b] + j_[a][b] + k_[a][b]) * 5 % 9 for b in range(2)] for a in range(2)]
t = [[(i_[a][b] - j_[a][b]) * 7 % 9 for b in range(2)] for a in range(2)]
print("(2,3):", orders([i_, j_, q, t], 9, 3))
\end{verbatim}
}

\end{document}